\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1.06in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{pdftitle={Noise Testing and Binary PAC Learning under Arbitrary Families of Marginals},pdfauthor={Xuyang Peng}}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\E}{\mathbb E}

\newcommand{\PP}{\mathcal P}
\newcommand{\HH}{\mathcal H}
\newcommand{\XX}{\mathcal X}
\newcommand{\YY}{\mathcal Y}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\TV}{\mathrm{TV}}

\newcommand{\Ber}{\mathrm{Ber}}

\newcommand{\sign}{\operatorname{sign}}
\newcommand{\opt}{\operatorname{opt}}
\newcommand{\fair}{\mathrm{Fair}}
\newcommand{\cN}{\mathcal N}
\newcommand{\cA}{\mathcal A}

\newcommand{\cV}{\mathcal V}
\newcommand{\euler}{\mathrm e}
\newcommand{\CA}{\mathsf{C}}
\newcommand{\RA}{\mathsf{R}}
\DeclareMathOperator{\Var}{Var}

\allowdisplaybreaks[2]
\title{Noise Testing and Binary PAC Learning\\under Arbitrary Families of Marginals}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
How much easier is it to detect irreducible noise than to learn a classifier?
Fix any binary concept class and any family of feature distributions. We characterize improper PAC learnability by the existence, at every positive noise level, of tests separating realizable examples from all laws with at least that much Bayes error. The critical noise level equals the asymptotic minimax error. It is also half the supremal mass on which a mixture of realizable models can hide the replacement of the true labels by independent fair bits, even when the replaced positions are disclosed.

For a test of length $k$ with paired advantage $\gamma$ against disclosed replacement on any mass at least $a$, the worst-case sample cost of learning to error $a/2$ at fixed confidence is $\Theta(ak^2\log(\mathrm e/a)/\gamma^2)$ for $0<a\le 1/8$, $ka\ge 1$ and sufficiently small $\gamma$. The lower bound holds even for error $2a$. For ordinary noise tests, if the learning sample complexity has exponent $\alpha\ge 1$, the possible testing exponents fill exactly the interval $[(1+\alpha)/2,\alpha]$. A local reduction removes the logarithm at every positive power rate.

We also convert a length-$k$ test of advantage $\gamma$ for correlation at least $\beta\in(0,1)$ against fair labels into an agnostic learner with excess error $\beta/2$ using $O(k^2/((1-\beta)^2\gamma^2))$ samples. The proof bounds the cumulative predictive value of the other observations in a test. It gives further bounds for multi-sample outcome indistinguishability.
\end{abstract}
\begingroup
\small
\makeatletter
\let\origsectiontoc\l@section
\renewcommand{\l@section}[2]{\vspace{-0.46em}\origsectiontoc{#1}{#2}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Introduction}

Suppose that a source produces independent examples with binary labels.
There are two ways to demonstrate that the labels carry structure.
One can predict them on new examples. Or one can distinguish the source
from every source for which even the best predictor makes frequent errors.
The second task may require much less data. Our question is how far apart
these two tasks can be when we know which feature distributions are possible
but do not know which one we are sampling.

For example, take an unknown labeling of a large finite set with uniform
sampling. A repeated point with two different labels disproves realizability.
At constant accuracy the birthday scale suffices to detect noise, whereas
predicting a random labeling requires seeing a positive fraction of the set.
At small error this picture changes. An alternative source can reduce the
sampling probabilities of the very points on which it introduces noise.
We will see how this freedom affects both the upper and lower bounds.

\subsection{The distribution-family problem}

Let $(\XX,\mathcal S)$ be a measurable space, $\PP$ a nonempty family of
probability measures on it, and $\HH$ a nonempty class of measurable maps
from $\XX$ to $\{-1,1\}$. For every $D\in\PP$ and $h\in\HH$ we allow the
\emph{clean} law $P_{D,h}$ of $(X,h(X))$ for $X\sim D$. Only one pair is
used throughout an experiment. The learner knows the two families. Its
output may be any binary classifier, with prediction jointly measurable
in the sample and the query, and also in an independent seed if used.
All products carry the product sigma field. We write
\[
 L_Q(g)=Q\{g(X)\ne Y\},\qquad
 b(Q)=\inf_g L_Q(g),\qquad
 \opt(Q)=\inf_{h\in\HH} L_Q(h).
\]
In $b(Q)$ the infimum ranges over all measurable classifiers. On arbitrary
spaces a conditional label probability is obtained by taking the
Radon--Nikodym derivative of $Q(\cdot,\{1\})$ with respect to $Q_X$.
Thus $b(Q)$ is the integral of the smaller conditional probability.

Benedek and Itai \cite[Section 7]{BI} asked for a characterization of
learnability under a family of distributions. For a single known marginal
the criterion is total boundedness in disagreement distance \cite{BI}.
For arbitrary families even uniform bounds on the covering numbers at
each scale fall short \cite{DKRZ,HKLMfamily}. We use the improper formulation
of Hopkins, Kane, Lovett and Mahajan \cite[Definition 8]{HKLMfamily},
with the measurability convention above. They place learnability strictly
between two requirements for estimating the marginal. Lechner and
Ben-David \cite[Section 6.1]{LB} exclude scale-invariant dimension
characterizations in their framework. Asilis et al.\ \cite[Appendix B]{Asilis}
give a finite-projection result under a closure condition on the family of
distributions. The criterion below varies with the scale and uses the laws
of tuples. It makes no closure assumption on $\PP$.

Write $n(\eps)$ for the least sample size for error at most $\eps$ with
probability at least $0.9$ under every clean law. We allow zero observations
and use infinity for an empty infimum. The uniform high-confidence
floor is the infimum of errors attainable with every confidence below
one, allowing the sample size to depend on the confidence. A test of length $k$ is a measurable
score in $[0,1]$ on a block of $k$ observations. Its expectation is its
acceptance probability. Let $T(\eps)$ be the minimum length for which
a test $F$ satisfies
\begin{equation}\label{eq:ordinary}
 \inf_{D,h}\E_{P_{D,h}^{\otimes k}}F\ge 2/3,\qquad
 \sup_{Q:\ b(Q)\ge\eps}\E_{Q^{\otimes k}}F\le1/3 .
\end{equation}
The second condition includes arbitrary feature marginals. A deterministic
labeling far from $\HH$ has Bayes error zero and carries no rejection
requirement. This distinction separates the question from testing
membership of a function in a concept class.

\subsection{Main results}

For a second comparison, attach to a clean observation a mark $B$ with
probability $q(X)$, where $q:\XX\to[0,1]$ is measurable. The marks are
generated independently across the block. The \emph{reset} experiment
replaces each marked label by a fresh independent fair sign. Both
experiments disclose the marks. We say a score on these triples has
\emph{paired gap} $\gamma$ at mass $a$ if
\begin{equation}\label{eq:paired}
 \E_{\CA}F-\E_{\RA}F\ge\gamma\quad
 \text{for every }D,h,q\text{ with }\int q\,dD\ge a ,
\end{equation}
where $\CA$ and $\RA$ denote clean and reset blocks of the same row.
The absolute level of the score may vary with the row. The reset law
after forgetting the mark has Bayes error $\int q\,dD/2$.

\begin{main}[The obstruction]\label{th:floor}
Let $r$ be the infimum over all sample sizes and learners of the worst
expected clean error. Then
\[
 r=\inf\{\eps\in(0,1/2]:T(\eps)<\infty\}
   =\frac12\sup\{a\in[0,1]:\text{mass }a\text{ can be hidden}\},
\]
where the first infimum is $1/2$ if its set is empty. The same $r$ is the
uniform high-confidence floor and the asymptotic minimax agnostic excess
over $\HH$ with $Q_X\in\PP$. In particular, PAC learnability is equivalent
to finite testing cost at every positive noise level up to $1/2$.
\end{main}

To hide mass $a$, one must make the clean and reset blocks
indistinguishable using the \emph{same} finite mixture of rows in both
experiments. Every row must have mass at least $a$. On a countable
discrete domain the requirement is arbitrarily small total variation
at every block length. On general spaces we compare after every finite
measurable partition of the feature tuple, as specified in
Section~\ref{sec:floor}. This gives a criterion entirely in terms of
the class and the distributions.

\begin{main}[Cost of a marked test]\label{th:sharp}
Given \eqref{eq:paired} with $0<a\le1$ and $0<\gamma\le1$, a deterministic
learner achieves error at most $a/2-\gamma/(64k)$ using
\[
 O\left(\frac{ak^2}{\gamma^2}\log\frac{\euler}{a}\right)
\]
observations at confidence $0.9$. There is an absolute $\gamma_0>0$ such
that for $0<a\le1/8$, $ka\ge1$ and $0<\gamma\le\gamma_0$ this bound is
optimal up to absolute factors, even if the required error is relaxed to $2a$.
\end{main}

The logarithm already appears for a uniform marginal at constant gap.
To show that the logarithm and the inverse square of the gap are
simultaneously necessary, we use rare positive examples from a shifted
Gaussian. The test must handle every placement of the marks and every
combination of a marginal and a concept, including mismatched pairs.

\begin{main}[Ordinary noise tests]\label{th:ordinary}
For $0<\eps\le1/16$ and $A\ge1$,
\begin{align}
 T(\eps)&\le n(\eps/2)+O(1/\eps), \label{eq:forward}\\
 n(\eps)&\le C\eps T(\eps)^2\log(1/\eps),\label{eq:global}\\
 n(\eps)&\le 3n(A\eps)+C A\eps T(\eps)^2 .\label{eq:local}
\end{align}
Consequently $n(\eps)=O(\eps T(\eps)^2)$ whenever
$n(\eps)\asymp\eps^{-p}$ for some $p>0$, as $\eps\downarrow0$.
For any finite learning exponent $\alpha\ge1$, the possible testing
exponents are exactly
\[
                       [(1+\alpha)/2,\alpha].
\]
Here the exponent of a cost $f$ is
$\limsup_{\eps\downarrow0}\log(1+f(\eps))/\log(1/\eps)$.
Every pair is attained with actual power laws by a fixed problem on a
countable domain.
\end{main}

For instance, a learning cost of order $\eps^{-3}$ is compatible with
every testing power between two and three. The logarithm in
\eqref{eq:global} for unrestricted problems remains an open issue.
Section~\ref{sec:uniform} explains why the uniform example for
Theorem~\ref{th:sharp} does not settle it.

For $Q_X=D\in\PP$ let $c(Q)=\sup_{h\in\HH}\E_Q[Yh(X)]=1-2\opt(Q)$.
A \emph{correlation refuter} has paired gap $\gamma$ at threshold
$\beta$ if
\begin{equation}\label{eq:refuter}
  \E_{Q^{\otimes k}}F-\E_{(D\otimes\fair)^{\otimes k}}F\ge\gamma
  \quad\text{whenever } c(Q)\ge\beta .
\end{equation}

\begin{main}[Agnostic learning]\label{th:agnostic}
If \eqref{eq:refuter} holds for $0<\beta<1$ and $0<\gamma\le1$, a deterministic learner
achieves, for every $Q$ with $Q_X\in\PP$ and with probability at least $0.9$,
\[
 L_Q(g)-\opt(Q)\le \frac{\beta}{2}
             -\frac{(1-\beta)\gamma}{32k}
 \quad\text{using}\quad
 O\left(\frac{k^2}{(1-\beta)^2\gamma^2}\right)
 \ \text{observations}.
\]
The coefficient $1/2$ is optimal. At the fixed threshold $\beta=3/4$
the dependence on $k,\gamma$ is optimal for sufficiently small gaps
and $k\ge2$.
\end{main}

\subsection{Relation to previous reductions}

Feldman \cite[Section 7.1]{FSQ} already identifies laws with large
Bayes error as the relevant alternatives for PAC learning in the
statistical query model. His dimensions take a supremum of decision
dimensions over individual reference laws, for distribution-free and
distribution-specific learning. Feldman and Ghazi
\cite[Definitions 3.9--3.10 and Theorem 3.11 in the preprint]{FG}
use scores on $k$ observations for a statistical query lower bound.
There the reference law is fixed when optimizing the score, and the
absolute difference of expectations is averaged over input laws.
In \eqref{eq:ordinary} one test on
iid data must work against all alternatives simultaneously, with
the clean marginal chosen from an arbitrary family.

Vadhan \cite{Vadhan} studies distribution-independent refutation in the
realizable setting. Kothari and Livni \cite[Definition 3 and Lemma 6]{KL}
consider a known marginal and distinguish correlation at least $\beta$
from independent fair labels with success probability $2/3$. Their
efficient reduction gives excess $\beta+\eta$ with $O(k^3/\eta^2)$
samples. Lange and Qiao \cite[Section 2.2]{LQ} state the family version
in error units, where the correlation threshold for error $u$ is $1-2u$.
For a fixed marginal on the Boolean cube and the same constant
success probabilities, Nimavat \cite[Lemma 3.3 and Section 3.2]{Nim}
already states the half threshold with an inverse-polynomial improvement,
via a hybrid argument and distribution-specific agnostic boosting
\cite[Theorem 3.4]{Fboost}. Edmonds, Nikolov and Pitassi \cite{ENP}
study noninteractive local privacy.

Our contribution to correlation refutation is the sample bound and
matching lower bound in $k,\gamma$ at a fixed threshold, with a
quantified margin and only a paired gap over the whole family.
The optimal statistical bounds here use separation.
Section~\ref{sec:explicit} gives a separate polynomial-time
reduction with access to the test's random tape.

The distinction between the two promises \eqref{eq:paired} and
\eqref{eq:refuter} matters. Testing clean data against completely random
labels can be easy because one known part of the domain is predictable.
The marked promise allows that part to be left alone. The correlation
promise instead requires the test to work for arbitrary conditional labels
as soon as some concept has sufficient correlation.

The list reduction of Hopkins et al.\ \cite[Theorem 2.2]{HKLM} already
transfers realizable to agnostic learnability. We use it to identify the
two floors. Theorem~\ref{th:agnostic} addresses a different quantitative
question, starting directly from a refuter. In particular the learner
does not have to know the actual marginal or generate samples from any
other marginal.

\paragraph{Proof strategy.}
In a hybrid proof a score difference is a sum of $k$ single-slot
differences. We instead factor a positive score into $k$ conditional
ratios. Their logarithms telescope, allowing the entire advantage to
pay for one prediction update.
For the exact statistical bounds, we compare the cumulative log loss of
prediction with and without the other $k-1$ observations. The advantage
of seeing these observations telescopes as well. This second argument
allows the useful comparison to be selected after observing the data.

For small marked mass we first use a capped exponential weight to reach
error $O(a)$. This part is related to smooth boosting \cite{Blanc}.
The test always receives the original feature law, with a changing mark
probability. For the ordinary test we exploit a freedom specific to
\eqref{eq:ordinary}. We change the feature marginal so that the remaining
prediction task at each slot has conditional probabilities bounded away
from zero and one. Squared loss then replaces log loss, yielding
\eqref{eq:local}.

The appendices give an extension to finite decisions and an application
to multi-sample outcome indistinguishability. The latter includes a
two-test counterexample to the linear dependence on block length in
\cite[Theorem 2.8]{RY}, and a replacement upper bound quadratic in
that length at fixed tolerance.

Throughout, logarithms are natural. Constants denoted by $C,c$ may change
between uses. All sample bounds round up to integers.

\section{A criterion in terms of mixtures}\label{sec:floor}

We first derive Theorem~\ref{th:floor} from the marked reduction in
Theorem~\ref{th:sharp}. Its proof below is independent of this section.

\begin{definition}\label{def:hidden}
Fix $a\in[0,1]$. For a row $(D,h,q)$ with $\int q\,dD\ge a$, a
block length $k$, and a finite measurable partition $\Pi$ of $\XX^k$,
let $P^\Pi_{D,h,q}$ be the probability table of the cell, the mark word
and the true label word. Let $J$ replace all marked labels by independent
fair signs, preserving the other entries. We say that \emph{mass $a$ can
be hidden} if for every $k,\Pi$ and $\delta>0$ there is a finite mixture
$U=\sum_j w_j P^\Pi_{D_j,h_j,q_j}$ of such rows with
$\|U-JU\|_{\TV}<\delta$. Here TV is half the $\ell^1$ distance.
\end{definition}

A row is drawn once for the whole block. The mixture may depend on the
block length, the partition and the tolerance. In particular the prescribed
amount of marked mass must be present in every component, even if it has
very small weight.

\begin{lemma}\label{lem:separate}
Mass $a$ can be hidden if and only if there is no finite-length test with
strictly positive paired gap at mass $a$. Under common domination by a
sigma-finite measure the tables can be replaced by the full block laws
in total variation.
\end{lemma}
\begin{proof}
At a fixed $k,\Pi$, consider the closed convex hull of the table differences
$P^\Pi_{D,h,q}-JP^\Pi_{D,h,q}$. If it misses zero, strict separation in
Euclidean space gives a score with positive gap. Shift and rescale the
coefficients to lie in $[0,1]$, using that the differences have total mass
zero. Conversely a positive-gap score can be rounded uniformly to finitely
many values preserving a positive gap. Take the common refinement of the
level partitions on $\XX^k$ for all possible mark and label words. This
gives a separating table score.

Under the domination assumption the differences of the full laws have
densities in a common $L^1$ space. If zero has positive distance from
their convex hull, Hahn--Banach separation and $L^1$ duality give a
bounded measurable score with positive gap. One may choose a representative
and clip on a null set. Rounding as above finishes the proof. The other
direction is contraction under taking a partition.
\end{proof}

In general testing, separation of convex sets of laws is classical.
For a general treatment without common domination see
Larsson, Ruf and Ramdas \cite{LRR}. The content here lies in which
differences are separated and in the learning consequence of separation.

\begin{proof}[Proof of Theorem~\ref{th:floor}]
If a learner using $m$ examples has worst expected clean error $r'$,
score it by its correctness on the last of $m+1$ examples, ignoring marks
and averaging over any seed. In a reset row the training and test
observations are independent, and every classifier has risk at least $a/2$.
Thus $r'<a/2$ gives a paired gap, so hidden mass $a$ forces $r\ge a/2$.
Conversely if $a>0$ cannot be hidden, Lemma~\ref{lem:separate} and
Theorem~\ref{th:sharp} give a classifier of error strictly below $a/2$
with constant confidence. Repeating independently and validating the
finite list on fresh data gives any desired confidence with an arbitrarily
small increase in error. Since the loss is bounded, this also gives
$r<a/2$. At the endpoint $1/2$ use the empirical majority of the two
constant classifiers. These arguments identify the expected and
high-confidence floors.

If $\eps>r$, the same held-out correctness score with $r'<\eps$ has
a uniform gap against all laws with $b(Q)\ge\eps$. Averaging this score
over independent blocks and thresholding gives \eqref{eq:ordinary}.
Conversely \eqref{eq:ordinary} gives \eqref{eq:paired} at $a=2\eps$ by
ignoring marks. This proves the testing formula.

For the agnostic assertion, use the list argument of \cite{HKLM}.
Apply a clean learner on a first feature block with every possible
binary labeling. For each fixed $h$, this list contains the output
obtained from its true labels. Its expected disagreement with $h$ under
the actual marginal is at most $r'$, so its expected risk under $Q$ is at
most $L_Q(h)+r'$. Select by empirical risk on an independent labeled
block, paying an arbitrarily small term by uniform concentration on this
finite list. Take the infimum over $h$ in the analysis. The high-confidence
version uses a high-confidence clean learner and the same argument.
Clean laws give both reverse inequalities. A bounded expected clean
error tending to zero and the PAC requirement are equivalent by Markov's
inequality and boundedness.
\end{proof}

\begin{example}[Why tuples matter]
Consider upper rays in the natural numbers with unrestricted marginals.
The smallest observed positive, predicting the empty ray if needed,
misses mass greater than $\eps$ with probability at most $(1-\eps)^m$.
Indeed in that case the sample misses the shortest initial segment of
the positive ray carrying mass greater than $\eps$. But for any finite
collection of one-coordinate partitions we can choose two distinct
points in one common cell, put equal mass on them and separate them by a
threshold. With every position marked, the word is exactly fair given
any product of those partitions. The order information in a partition
of the tuple is essential.
\end{example}

\begin{example}[Maximum hidden mass with uniformly bounded covers]
This illustrates the failure of a metric entropy criterion
\cite{DKRZ,HKLMfamily}. Take disjoint blocks of pairs over the field of
size $N_j=2^{2j}$, $j\ge1$. For each polynomial $P$ of degree at most $j$
take the uniform marginal on its graph. The corresponding concept gives
on this graph a fixed nonzero binary linear functional of the formal
derivative $P'(x)$, and is zero elsewhere, using bit labels. Include the
zero concept and allow all pairs of marginals and concepts.
Different graphs in the same block meet in at most $j$ places.
For any fixed accuracy, two concepts therefore suffice to cover the
class under each marginal in large blocks. The remaining blocks are finite.

Mix the matched pairs with a uniform polynomial and mark every point.
For $j\ge2k-1$, at $k$ distinct abscissas the values and derivatives
are independent uniform field elements. Indeed the evaluation map on
polynomials of degree below $2k$ is bijective, since a kernel element
has $k$ double roots. This works in characteristic two. Given all the
features on this event, the labels are independent fair bits. The
collision probability is at most $\binom{k}{2}/N_j$, so the error floor
is $1/2$. Adding a common point of mass $1/2$ labeled zero and halving
the other masses gives floor $1/4$ by marking the old block and using
empirical majority there. Completely random labels can now be detected
by looking at the common point alone.
\end{example}

\section{From a block score to a prediction update}\label{sec:prefix}

Here is the calculus used in both the constructive and statistical
reductions. Let a side variable be disclosed at each slot. Conditional
on the side tuple the reference experiment uses independent labels
with specified probability vectors $v_i$. Under the real experiment,
take the same side tuple and the actual labels. Only the reference
conditionals need to be known. In the marked experiment the side
information consists of the features, marks and all unmarked labels.
The latter have point-mass reference distributions.

\begin{lemma}[Prefix ratios]\label{lem:prefix}
Let $F\in[0,1]$ be a score with real minus reference gap $G$. Given
the side tuple, let $F_i$ use the actual labels through $i$ and average
over independent reference labels in the remaining slots. For
$0<\lambda\le1$ set
\[
 R_i(y)=\frac{1+\lambda F_i(\ldots,y)}{1+\lambda F_{i-1}(\ldots)} .
\]
Then $1/2\le R_i(y)\le2$, $\sum_y v_i(y)R_i(y)=1$, and
\begin{equation}\label{eq:prefix}
 \sum_{i=1}^k\E_{\CA}\log R_i(Y_i)
 \ \ge\ \lambda G-\frac{\lambda^2}{2}\Pr_{\CA}(E).
\end{equation}
One may take $E$ to be the entire experiment or any event outside
which $F_k=F_0$.
\end{lemma}
\begin{proof}
The denominator averages the numerator over the current reference label.
The log ratios telescope to $\log(1+\lambda F_k)-\log(1+\lambda F_0)$.
Use $x-x^2/2\le\log(1+x)\le x$ for $x\ge0$ on $E$, and
$\E_{\CA}F_0=\E_{\RA}F$.
\end{proof}

Each insertion uses a fresh query and $k-1$ other observations called the
\emph{context}. One can use the same context, in order, for every
insertion. Integrating over the query and context separately for each
$i$ gives the same summands as in \eqref{eq:prefix}.

\paragraph{The binary channel.}
For positive probabilities $p_y=p_y(x)$ on the signs, let $g$ be the
more probable sign, with ties to $+1$. Set
\begin{equation}\label{eq:q}
 q_y=\min(1,p_{-y}/p_y),\qquad z_y=yq_y,\qquad d_y=-g z_y .
\end{equation}
Mark with probability $q_y$ on observing label $y$. Under the forecast,
both signs have the same marked mass $p_yq_y=\min(p_+,p_-)$.
On a mistake the mark is certain. For each sign $h$,
\begin{equation}\label{eq:binary}
 \sum_y p_y d_y=0,\qquad
 d_y=2\ind_{\{y\ne g\}}-q_y,\qquad
 (h-g)y\le(h-g)z_y .
\end{equation}
The last inequality is equality on a mistake, and on a correct
prediction $(h-g)y\le0$.

At a forced mark write the ratio as $R_i(y)=1+yD_i(x)$.
Then $|D_i|\le\lambda/2$, directly from the fair denominator.
At an unmarked slot the realized ratio is one. For correlation refutation
use as $F$ the given test averaged over fresh fair signs at all unmarked
positions. It sees conditional mean $z_y$ in the real experiment and
independent fair signs in the reference experiment.

\begin{lemma}[Log-loss step]\label{lem:step}
For either score above define a forecast from the context by
\[
 p^+_y(x)=p_y(x)\,\E_{i,B_{-i}}\big[1-q_y(x)+q_y(x)R_i(y)\big],
\]
where $i$ is uniform, the other marks are generated from the observed
context, and the inserted position is forced marked in $R_i$.
For $\Phi_Q(p)=\E_Q[-\log p_Y(X)]<\infty$, we have
\[
 \E[\Phi_Q(p)-\Phi_Q(p^+)]\ge (\lambda G-\lambda^2/2)/k .
\]
\end{lemma}
\begin{proof}
The multiplier has mean one under $p$ by the equal marked masses.
Concavity of log lower bounds the gain by
$\E[q_Y(X)\log R_i(Y)]$. This is the average inserted log ratio,
including the zero log contribution when unmarked. Apply
Lemma~\ref{lem:prefix}.
\end{proof}

All auxiliary expectations here are finite sums for a deterministic
score. A randomized test can first be replaced by its acceptance
probability. Section~\ref{sec:explicit} also treats a Boolean test evaluated
with specified random tapes.

\section{The predictive value of the context}\label{sec:budget}

We next prove the statistical upper bound in Theorem~\ref{th:agnostic}
and give the last stage of Theorem~\ref{th:sharp}. The issue is how
to choose between improving a forecast by calibration and improving it
by a block test. Estimating the test gap anew at every step can introduce
another inverse square of the gap. We instead bound the gain from the
best comparison chosen after the whole training stream is known.

\subsection{An inequality for predictable comparisons}

For now fix a positive normalized linear functional $\Lambda$ on all
bounded functions of the row. The row may be a clean pair or an agnostic
law. Averages denoted by $\E$ in this section first integrate any iid
data and coins within a row, then apply $\Lambda$. This convention uses
only bounded row functions and finite summation. In particular it does
not require a measurable parametrization of the rows.

Let $H_t$ be the infimum of average log loss when predicting a fresh
label from its feature and $t$ ordinary examples. Minimize over jointly
measurable forecasts with both probabilities bounded away from zero by
some forecast-dependent constant. Then $0\le H_{t+1}\le H_t\le\log 2$.
We may give every forecaster common initial data, with any joint
averaging functional on row and initial data, provided the subsequent
samples are iid from the row. In this case $H_0$ includes access to the
initial data. For a finite horizon choose $p_t$ within $\xi$ of $H_t$,
where $\xi$ may be arbitrarily small.

Write $S=(Z_1,\ldots,Z_{m+n})$ for the stream, $Z_i=(X_i,Y_i)$, and let
$U$ consist of $l$ additional independent examples from the same row.
At times $m\le t<m+n$, comparison $j$ proposes a multiplier
$R_{t,j}(x,y)\in[1/2,2]$ satisfying
\[
                        \sum_y p_t(y\mid x)R_{t,j}(x,y)=1.
\]
It may use the initial data, $U$, and the first $t$ stream observations.
Its average population log gain, conditional on the row and the data, is
\[
 A_j=\frac1n\sum_{t=m}^{m+n-1}
            \int\log R_{t,j}(x,y)\,dQ(x,y).
\]

\begin{lemma}[Prediction budget]\label{lem:budget}
For a finite family with positive weights $\pi_j$ summing to one,
\begin{equation}\label{eq:budget}
 \E\max_j\left\{\frac n8 A_j-2\log(1/\pi_j)\right\}
 \le l H_m+n\xi.
\end{equation}
\end{lemma}
\begin{proof}
First transfer the realized gains to population gains, retaining a
one-sided bound. Set $B_{t,j}=1+(R_{t,j}-1)/8$. For $-1/2\le z\le1$,
\[
 \frac{1}{1+z/8}
 =1-z/8+\frac{z^2}{64(1+z/8)}
 \le1-\tfrac18\log(1+z),
\]
using $z-\log(1+z)\ge z^2/4$. Let $W_j=\prod_t B_{t,j}(Z_{t+1})$.
Given the row, initial data and $U$, the conditional mean of the next
inverse factor is at most the exponential of minus one eighth of the
next population log gain. Iteration gives
$\E[\exp(nA_j/8)/W_j]\le1$. Sum with weights $\pi_j$ and apply Jensen
to the logarithm to obtain
\[
 \E\max_j\{nA_j/8-\log W_j-\log(1/\pi_j)\}\le0 .
\]
Pathwise $\log W_j-\log(1/\pi_j)\le\log\sum_i\pi_i W_i$.
The right side is the realized log gain of the mixture of the forecasts
$p_t B_{t,i}$ against $p_t$, updating weights by their realized factors.
At time $t$ this mixture uses $t+l$ examples. Its expected improvement
is at most $H_t+\xi-H_{t+l}$. Summation leaves at most $lH_m+n\xi$,
proving \eqref{eq:budget}.
\end{proof}

The selected index can depend on the entire stream, the row and $U$.
The individual comparisons are predictable for their fixed indices.
We will encode only a word of marks, even though each one can depend on
a choice among $n$ different forecasts.

\subsection{Charging one test to the budget}

Conditional on the completed stream and row, give each fresh example an
independent uniform time $t$ among the $n$ indices. Apply
\eqref{eq:q} with $p_t$. Write $R$ for the mean error of $g_t$, $b$ for
the mean of $q_{t,Y}$ and $D$ for the mean of $d_{t,Y}$, averaging over
time and the fresh example. Thus $R\le b$ and $D=2R-b$.
The two multipliers $1\pm\eta d_{t,y}$ with no additional observations
give, for $0<\eta\le1/2$ and $n\xi\le 1$,
\begin{equation}\label{eq:calib}
             \E |D|\le \eta\E b+C/(n\eta).
\end{equation}
Indeed use $\log(1+v)\ge v-v^2$ for $|v|\le1/2$, $d_{t,y}^2\le q_{t,y}$
and the better sign in Lemma~\ref{lem:budget}.

Now fix an insertion slot $i$ and take $l=k-1$. Comparisons are
indexed by bit words specifying the marks on $U$. For each word compute
the forced-mark ratio $R_i(y)$ of Section~\ref{sec:prefix}. The multiplier
at time $t$ is
\begin{equation}\label{eq:expert}
                       1-q_{t,y}+q_{t,y}R_i(y).
\end{equation}
This is normalized under $p_t$ and predictable. Include also the null
multiplier one.

Let $E$ be an event depending on the row and stream. Allow a thinning
factor $r\in[r_0,1]$ depending on the same data, where $r_0>0$ is fixed. Off $E$ select the null comparison. On $E$ generate
the context word with probabilities $r q_{t,Y}$ using independent
uniform times. Denote by $G$ the conditional gap in the experiment with
these thinned marks at \emph{all} positions. If the mean description
cost $\E\log(1/\pi_j)$ of the selected comparison is at most $B$ at each
insertion, then
\begin{equation}\label{eq:charge}
 \E\left[\frac{\ind_E}{r}
 \left(\lambda G-\frac{\lambda^2}{2}\min(1,krb)\right)\right]
 \le \frac{8k}{n}\big((k-1)H_m+2B+n\xi\big).
\end{equation}
To verify this, use concavity to lower bound the inserted gain in
\eqref{eq:expert} by $q_{t,Y}\log R_i(Y)$. Multiplying by $r$ gives
exactly the expected log ratio for the thinned insertion. For each row
and stream, all slots now have the same law with independent time
indices. Sum over $i$ and use \eqref{eq:prefix}. When there are no
marks the score equals its reference average, so the union bound gives
the factor $\min(1,krb)$. Applying \eqref{eq:budget} separately for each
$i$ proves \eqref{eq:charge}. In particular the thinning factor is absent
from the multiplier itself.

\subsection{Correlation and the last stage of marked learning}\label{sec:last}

\paragraph{Correlation.}
Take $m=0$, $r=1$ and the uniform code on bit words plus the null
comparison, so $B\le k\log 2$. Apply \eqref{eq:charge} to the event
$G\ge3\gamma/4$ with $\lambda=\gamma/2$. Its average probability is
$O(k^2/(n\gamma^2))$.

The refuter receives, on the real side, the law $Q_z$ of a sign of mean
$z_{t,Y}$ given the original example and time. On the reference side
it receives fair signs. Write $\rho=\gamma/(4k)$. If
$c(Q_z)\ge\beta-\rho(1-\beta)$, mix $Q_z$ with weight $\rho$ of samples
from the same marginal labeled by a single nearly maximizing $h$.
This reaches the promise since
\[
 (1-\rho)(\beta-\rho(1-\beta))+\rho
 =\beta+\rho^2(1-\beta)>\beta .
\]
The real block changes with probability at most $k\rho$, and the
reference law is unchanged. Thus outside the displayed event
$c(Q_z)<\beta-\rho(1-\beta)$. Averaging \eqref{eq:binary} over the
times gives
\[
 2(R-\opt(Q))\le c(Q_z)+D.
\]
Put $s=(1-\beta)\gamma/(32k)$. At $n=\lceil C/s^2\rceil$ the probability
of $|D|>2s$ is arbitrarily small for sufficiently large $C$, by
\eqref{eq:calib} with $\eta=1/\sqrt n$. Outside both failures we have
$R\le\opt(Q)+\beta/2-3s$.

\paragraph{Marked learning from a preliminary forecast.}
Suppose the initial data give
$H_0\le C_0 a\log(\euler/a)$ for an absolute $C_0$.
Use $m=0$, $v=\min(1,ka)$ and $s=\gamma/(64k)$. Coupling a clean
experiment to a reset with constant mark probability $a$ gives
$\gamma\le ka/2$. On $E=\{b\ge a-8s\}$ use $r=\min(1,a/b)$.
If $b\ge a$ then $rb=a$. Otherwise increase the marking probability
to reach mean $a$ by mixing with the all-mark channel. This changes
each block law by TV at most $k(a-b)$, by monotone coupling at each
position. Thus $G\ge3\gamma/4$ throughout $E$.

Give half the code weight to the null comparison and use independent
bits with probability $\min(a,1/2)$ for the remainder. Conditional on
the stream and row on $E$, each selected bit has mean at most $a$ after
averaging over $U$ and the times. Hence $B=O(1+ka\log(\euler/a))$.
Use $\lambda=\gamma/(2v)$, so the parenthesis on the left of
\eqref{eq:charge} is at least $\gamma^2/(4v)$ on $E$. At
\begin{equation}\label{eq:wind}
 n=\left\lceil C\frac{kv}{\gamma^2}
                  \big(ka\log(\euler/a)+1\big)\right\rceil
\end{equation}
we can make $\E[\ind_E/r]$ arbitrarily small. This also bounds
$\E b\le a+a\E[\ind_E/r]\le2a$. Since $n\ge Cak^2/\gamma^2$,
\eqref{eq:calib} with $\eta=1/\sqrt{na}$ gives $|D|\le2s$ except with
arbitrarily small fixed probability. Outside both failures
$R=(b+D)/2\le a/2-3s$. The window \eqref{eq:wind} costs
$O(ak^2\log(\euler/a)/\gamma^2)$, including when $ka<1$.

\subsection{A single deterministic classifier}\label{sec:uniformize}

Here are the details of passing from average statements under arbitrary
row functionals to the uniform guarantees. This step avoids a logarithm
in the length of a candidate list.

\begin{lemma}\label{lem:uniform}
Fix $0<s\le v/8$, $v\le1$, and row-dependent targets $B_Q$ with
$B_Q-3s\le v$. Suppose that for every $\Lambda$ as above there is a
deterministic procedure on $N$ samples producing a finite mixture of classifiers with
fixed weights whose mean risk, conditional on the data, is at most
$B_Q-3s$ except with $\Lambda$-average failure probability at most
$10^{-3}$. There is a deterministic learner on $N+O(v/s^2)$ observations
of risk at most $B_Q-s$ with probability at least $0.9$ on every row.
\end{lemma}
\begin{proof}
Consider in the space of bounded row functions the failure probabilities
of all such procedures, before averaging over any $\Lambda$. If their
convex hull misses the open set $\{f:\sup_Q f(Q)<0.002\}$, separation
in the supremum norm gives a nonzero continuous functional whose infimum
on the hull is at least its supremum on this open set. It is positive
since the open set is downward closed. Normalizing contradicts the
hypothesis. Thus a finite outer mixture has uniformly small failure.

Run all the procedures in this outer mixture on the same stream. With
probability at least $0.992$ at least three quarters of their weight has
risk at most $b_0=B_Q-3s$. Write $w_j,l_j$ for the outer weights and
the conditional mean risks. On $m'=C v/s^2$ fresh examples estimate each
$l_j$ by $\widehat l_j$, averaging exactly over the inner mixture. Keep
the lowest half of the weight by estimated risk, breaking ties by a
fixed index order and taking only the required fraction of the last weight.

We give the validation estimate conditional on a stream with the stated
good weight. In particular $0\le b_0\le v$. The weighted empirical
excess $(\widehat l_j-b_0)_+$ of the retained half is bounded by that of
all good procedures, of expectation at most $\sqrt{v/m'}$. Also,
\[
 \E\sum_j w_j
 \left(\tfrac14(l_j-b_0)_+-(\widehat l_j-b_0)_+\right)_+
 \le C'\left(\sqrt{v/m'}+1/m'\right).
\]
For $l_j\le2v$ use the absolute mean deviation. For $l_j>2v$ a positive
summand requires $\widehat l_j<5l_j/8$, with cost at most
$l_j\exp(-c m'l_j)$ by the multiplicative Chernoff bound.
By Markov's inequality, the retained mixture after normalization has
risk at most $B_Q-2s$ with probability at least $0.97$ for large $C$.

Threshold its probability of predicting $+1$ at a common level in
$[0,1]$. Averaging uniformly over the level gives the retained risk.
The set of possible probabilities is finite since both levels of mixing
use finitely many weights and the retained fractions have finitely many
possibilities. Minimize empirical error over the resulting threshold
rules on another $m'$ examples.

For rules of true error at most $u$, the expected supremum of the absolute
estimation errors is at most $C'\sqrt{u/m'}$. Indeed the positive-label
errors are nested and the negative-label errors are nested in reverse
order. For each family symmetrization reduces the bound to that for
the maximum of partial sums of random signs on the largest such set of
mass at most $u$. The $L^2$ maximal inequality and Jensen give the claim.
Apply Markov at $u=2v$ for accuracy $s/3$, and at $u=2^{j+1}v$, $j\ge1$,
for accuracy $2^jv/4$ on the successive higher bands. The latter failure
probabilities sum to $O(1/\sqrt{m'v})$. On success the empirical minimizer
has risk at most $B_Q-s$. Choosing $C$ large gives the stated confidence.
\end{proof}

Apply Lemma~\ref{lem:uniform} in the correlation case with
$B_Q=\opt(Q)+\beta/2$, $v=1$, discarding rows with $B_Q\ge1+s$ on which
every output succeeds. This proves the upper bound of
Theorem~\ref{th:agnostic}. In the marked case use $B_Q=a/2$, $v=a$.
The extra samples fit \eqref{eq:wind}. We next construct the initial
data needed there.

\section{Learning from a marked test}\label{sec:marked}

\subsection{An initialization with a capped exponential weight}

For $a\ge1/8$ the uniform forecast already gives the required bound
on $H_0$. For smaller $a$, we first reach error $5a$. A mistake should
continue attracting weight even when the current score is confidently
wrong. We cap the weight at one, and raise a common offset when too
little mass remains marked. Since the individual updates are small, one
estimate of the mass suffices for several consecutive steps.

Let $f$ be a real score and $B$ a scalar, initially $f=0$, $B=\log a$.
For a clean example set
\[
 z=B-Yf(X),\qquad q(z)=\min(1,\exp z),\qquad
 \phi(z)=
 \begin{cases}\exp z&z\le0,\\1+z&z\ge0.\end{cases}
\]
Use the potential $V=\E\phi(z)-4aB$ and mass $b=\E q(z)$ within the
unknown row. The initial potential is $a+4a\log(1/a)$. While
$\sign f$ errs on more than $4a$, $V\ge0$. Indeed if $B\ge0$ each
mistake contributes at least $B$ to $\phi$, and if $B<0$ both terms
are nonnegative.

\paragraph{One score step.}
Mark with probability $q(z)$. Use a fresh context of $k-1$ examples
and the forced-mark ratios of Lemma~\ref{lem:prefix} with
$\lambda=\gamma$. This use of the lemma needs no forecast normalization.
Write $R_i(y)=1+yD_i(x)$ as before and update
\[
            f(x)\ \longleftarrow\ f(x)+\tfrac13\E_{i,B_{-i}}D_i(x).
\]
The query mark is forced, so $D_i$ can be computed without the query
label. Pointwise $|\Delta f|\le\gamma/6$. Since $\phi'=q$,
\[
      \phi(z-v)\le \phi(z)+q(z)(-v+v^2)\qquad(|v|\le1/2).
\]
For example, integrate the derivative using
$q(z+t)\le q(z)\exp t$ for $t\ge0$ and the reverse inequality for
$t\le0$. Also $t-t^2/3\ge\log(1+t)$ for $|t|\le1/2$ by differentiation.
By Jensen and the prefix bound, the expected decrease in $V$ is at least
\[
 \tfrac13\E[q(z)\log(1+YD_i(X))]
 \ge \frac{\gamma G-\gamma^2/2}{3k},
\]
where $G$ is the current paired gap. At $b\ge a$ the decrease is at
least $\gamma^2/(6k)$. At $b<a$ the potential increase is at most
$C\gamma a$ by the pointwise update bound.

\paragraph{One epoch.}
Estimate $b$ by its empirical mean on
$P=\lceil C a^{-1}\log(\euler ka/\gamma)\rceil$ new examples.
If this estimate is below $2a$, increase $B$ by $1/8$ and leave $f$
fixed. Otherwise leave $B$ fixed and take $r=\lceil1/\gamma\rceil$
successive score steps with fresh contexts.

For $b\le3a$ the offset change decreases $V$ by at least
$(4-3\exp(1/8))a/8$, by integration in $B$. For $b\ge3a/2$ the
score steps decrease it in expectation by at least $r\gamma^2/(6k)$.
Indeed each intermediate mass is at least
$b\exp(-r\gamma/6)\ge a$. Thus both choices work on the overlap.
Below $3a/2$ the wrong choice has probability at most $\exp(-cPa)$
and costs at most $C'a$ in expected increase. Above $3a$ the wrong
choice has probability at most $\exp(-cPb)$ and costs at most $C'b$.
These bounds follow from multiplicative Chernoff and the single-step
estimates. Since $ka/\gamma\ge2$, choosing the pilot constant large
makes both expected costs small compared with $\gamma/k$. Every epoch
has conditional expected decrease at least $c'\gamma/k$.

\paragraph{Stopping and selection.}
Record the classifiers at all epoch boundaries. In the analysis stop at
the first boundary of error at most $4a$. At a crossing from a bad
classifier its old mistakes have mass greater than $4a$ and satisfy
$z_{\rm new}\ge B_{\rm new}-1$ since $|\Delta f|\le1$. Thus the stopped
potential is at least $-4a$, including when $B_{\rm new}\le1$.
Summing the conditional drift up to a deterministic cap and then letting
the cap grow bounds the mean stopping time by
$C(ka/\gamma)\log(\euler/a)$. A sufficiently large constant multiple of
this bound as a cap gives a good candidate with arbitrarily high fixed
confidence. Each epoch uses at most $P+rk=O(k/\gamma)$ observations.

For a list of length $J$, validate independently at cutoff $9a/2$ with
$O(a^{-1}\log(2J))$ observations. Multiplicative Chernoff separates
error at most $4a$ from error above $5a$. This validation fits the claimed
cost because $J=O((ka/\gamma)\log(\euler/a))$ and $ka/\gamma\ge2$.
Take the total failure probability here below $10^{-4}$.

\subsection{Conditioning the last stage}

Fix the row functional $\Lambda$. On successful initialization assign
probability $a$ to the label opposite the selected classifier. The log
loss is at most $-\log(1-a)+5a\log(1/a)$. To exploit this bound without
amplifying the success probability to $1-O(a)$, use as the initial
functional on row and initial data the map
\[
       f\ \longmapsto\
       \frac{\Lambda\big(Q\mapsto\E_{\rm init|Q}[\ind_{\rm success} f]\big)}
            {\Lambda\big(Q\mapsto\Pr_{\rm init|Q}(\text{success})\big)} .
\]
The denominator is at least $1-10^{-4}$. All subsequent examples remain
iid within each row. The smoothed forecast witnesses $H_0\le C a\log(\euler/a)$
under this functional. Apply the marked argument of Section~\ref{sec:last}
with average failure below $10^{-4}$. Reverting to the original functional
adds at most the initialization failure probability. The construction
of a learner by Lemma~\ref{lem:uniform} uses only ordinary observations.
The conditioning event enters solely in choosing an averaging functional
in the proof. This completes the upper bound in Theorem~\ref{th:sharp}.

\section{Why the marked bound is sharp}\label{sec:lower}

We begin with the source of the logarithm. Take all labelings of $N$
equiprobable points. Accept if no point bears conflicting labels.
On resetting marks of probabilities $q_j$ the two conditional label
probabilities at $j$ are $q_j/2$ and $1-q_j/2$. Poissonize the sample
size to mean $k/2$. Conflicts are independent across points. For $k\le N$
their probabilities sum to at least $c(k/N)^2\sum_j q_j\ge ca k^2/N$.
Thus $k=C\sqrt{N/a}$ gives gap at least $1/3$ for large $C$ and
$Na\ge C^2$, by subtracting the upper tail of the Poisson sample size.
Independent fair target bits force $\Omega(N\log(1/a))$ samples for
error $2a$ when $a$ is small. The number of unseen points has mean
$N(1-1/N)^n$ and variance at most its mean by negative pairwise
covariance. For $n\le cN\log(1/a)$ this mean exceeds $16Na$ with a
small enough $c$. Conditional on features, observed labels and seed,
errors at unseen points are independent fair bits. The conclusion
follows by concentration on these two counts.

For small gaps a collision test gives too little signal. We instead
compare the direction determined by rare positives with the direction
suggested by the marked signs. To make every pair of a concept and a
marginal admissible, we include a second score for rows on which the
marks are highly biased.

\subsection{Shifted Gaussian rows}\label{sec:shift}

Take $a$ below a sufficiently small numerical constant. Set
\[
 L=\log(1/a),\quad t=8a,\quad T=C_0\sqrt L,\quad
 m=\max(1,\lfloor ka/4\rfloor),
\]
where $C_0$ is a large absolute constant. We will give a gap at least
$c mT^2/\sqrt d$ for $d$ sufficiently large compared with $T^2$ and
$mL$, and $mT^2/\sqrt d$ sufficiently small. Choose
\begin{equation}\label{eq:dim}
                    d=\lfloor(c mT^2/\gamma)^2\rfloor
\end{equation}
with $c$ decreased if needed. For sufficiently small absolute $\gamma_0$
the required conditions hold uniformly for $ka\ge1$, $\gamma\le\gamma_0$.

Let $\rho=1/(16C_0^2)$. Take a set $W$ of $\lfloor\exp(c_0d)\rfloor$
unit vectors with pairwise inner products at most $\rho$. Independent
uniform spherical points and the spherical cap bound give such a set
for $c_0>0$ sufficiently small depending only on $\rho$.
Take concepts $h_w(x)=\sign(w^\top x-T/2)$ and marginals $D_w$ with
two components given by these sampling rules.
\begin{itemize}
\item with mass $t$, draw $\cN(Tw,I_d)$ conditioned on $w^\top X\ge T/2$,
\item with mass $1-t$, draw $\cN(0,I_d)$ conditioned on $w^\top X<T/2$.
\end{itemize}
On a matched row the positive probability is $t$. On a mismatched
row it is at most $a/100$ by Gaussian tails, since the shifted mean
in the direction of the classifier is at most $\rho T$ and the two
conditioning events each have probability at least $1/2$.

\paragraph{The test.}
The first score is the product of the first two marked signs, zero
when fewer than two are marked. Its reset mean is zero, and its
clean mean is
\[
                 \Pr(\#\text{marks}\ge2)(2p-1)^2,
          \qquad p=\Pr(Y=1\mid B=1).
\]
The probability factor has a positive absolute lower bound by $ka\ge1$
and small $a$. For instance require a mark in each half.

For the second score, in the first $\lfloor k/2\rfloor$ slots average
the features of the first $m$ positive examples to get $Z$. In the
remaining slots take the first $m$ marked examples and set
$S=\sum_{j=1}^m Y_jX_j$. Return
\[
                         \sin(\langle Z,S\rangle/\sqrt d)
\]
or zero if either count is insufficient. The reset expectation is zero
by symmetry of the selected signs in the second half, conditional even
on the first half. In the clean experiment $p\ge1/4$ implies a matched
row. Both counts then suffice with probability bounded below by an
absolute constant, by binomial tails and the choice of $m$.
Conditional on sufficiency, the selected observations in either half
are iid from the corresponding conditional law, and the halves are
independent.

\paragraph{Robustness to mark placement.}
Under this conditioning write $Z=A w+G_\perp/\sqrt m$, where $A$ averages
$m$ independent $\cN(T,1)$ variables truncated below at $T/2$, and
$G_\perp$ is a standard Gaussian on $w^\perp$, independent of $A$ and $S$.
Thus $\E A\ge T/2$ and $\E A^2\le C T^2$.
For $B'=w^\top S$ we claim
\begin{equation}\label{eq:signed}
                  \E B'\ge c mT,\qquad \E(B')^2\le C m^2T^2 .
\end{equation}
Positives contribute at least $pT/2\ge T/8$ per draw. The adverse
contribution of negatives is at most
$T/16+2\E[|G|\ind_{\{G>T/16\}}]/a$ for a scalar standard Gaussian $G$.
Choosing $C_0$ large makes this less than $3T/32$.
The conditional second moment of $w^\top X$ is $O(T^2)$ by splitting
the centered Gaussian at absolute value $2T$ and paying at most $2/a$
on its tail. This proves \eqref{eq:signed}.

Integrating out $G_\perp$ gives the conditional mean
\begin{equation}\label{eq:damping}
          \E\left[\exp\left(-\frac{\|S_\perp\|^2}{2md}\right)
                          \sin(AB'/\sqrt d)\right].
\end{equation}
The damping factor can depend on $B'$. Before marking, $Y X_\perp$
is a standard perpendicular Gaussian because the sign is determined by
the mixture component. Hence the joint law of the $m$ marked
perpendicular vectors, including their signs as factors, has density at
most $a^{-m}$ against $m$ independent such Gaussians. For each fixed
small $\eta>0$ the chi-square tail bound gives
\[
 \Pr\left(\left|\frac{\|S_\perp\|^2}{md}-1\right|>\eta\right)
                  \le 2\exp(mL-c_\eta d)
\]
for sufficiently large $d$. By Cauchy--Schwarz and \eqref{eq:signed},
the damped mean of $B'$ differs from $\exp(-1/2)\E B'$ by at most
$C mT(\eta+\sqrt{2\exp(mL-c_\eta d)})$. Choose $\eta$ small, then
$d/(mL)$ large. This leaves a lower bound $c mT$.
Independence of $A$ gives a linear term at least $c mT^2/\sqrt d$
in \eqref{eq:damping}. The error from $|\sin x-x|\le x^2$ is
$O(m^2 T^4/d)$, which is absorbed by our choice of dimension.

Thus if $p\ge1/4$ the second score has clean expectation at least
$c mT^2/\sqrt d$ and the first has nonnegative expectation. If $p<1/4$,
the first has a constant positive mean. Add a sufficiently small
constant multiple of the second to the first and rescale affinely to
$[0,1]$. This gives the required gap on every row.

\paragraph{Learning requires information about the direction.}
For a fixed classifier let $A_+$ be its positive set.
If it attains error at most $2a$ for even one matched direction, the
negative component and the discarded Gaussian tail give
$\Pr_{\cN(0,I_d)}(A_+)\le4a$. For every direction where it succeeds,
$\Pr_{\cN(Tw,I_d)}(A_+)\ge1/2$ by the positive component.
If there are $s$ such directions, the likelihood ratio of the equal
mixture of these unconditioned shifted Gaussians against $\cN(0,I_d)$
has squared $L^2$ norm at most
\[
 \frac{\exp(T^2)}{s}+\exp(\rho T^2).
\]
Indeed the inner product of two likelihood ratios is
$\exp(T^2\langle w,w'\rangle)$. Cauchy--Schwarz gives
$1/4\le4a(\exp(T^2)/s+\exp(\rho T^2))$. Since $\exp(\rho T^2)=a^{-1/16}$,
we have $s\le\exp(O(T^2))$. The success fraction under a uniform
direction is therefore at most $\exp(-c_1d)$.

For one matched observation use as reference the same label probabilities
and independent $\cN(0,I_d)$ features. The negative conditional KL
divergence is $-\log\Pr(G<T/2)=O(a)$. The positive conditional divergence
is $O(T^2)$ by the Gaussian shift likelihood and truncation. The cost per
draw is $O(aT^2)$. Compare the joint law of the uniform direction, data
and independent seed to the product of the uniform direction, reference
data and seed. Under the latter law success has probability at most
$\exp(-c_1d)$ by the fixed-classifier argument. Under the former it must
be at least $0.9$. Applying data processing to this binary event yields
\[
       O(naT^2)\ge 0.9c_1d-\log2 .
\]
By \eqref{eq:dim} and $m\asymp ka$ this is the claimed lower bound.

\subsection{A bounded weak test for a Gaussian first moment}\label{sec:gauss}

We finish the range of $a$ bounded away from zero, and obtain a lower
bound for correlation refutation. Pairwise signed inner products arise
in passive Gaussian halfspace testing \cite{BBBY}, using the connection
with first moments \cite{MORS}. Here the required advantage can be very
small. We need a bounded score whose clipping error in the \emph{difference}
of means is correspondingly small, uniformly over conditional labels.

\begin{lemma}\label{lem:gaussian}
Suppose $X\sim\cN(0,I_d)$ and $Y$ is any sign. Write $\mu=\E[YX]$.
For every fixed $b>0$ and $2\le k\le\sqrt d$, there is a single score
$F\in[0,1]$ and a number $A\asymp_b k/\sqrt d$ such that
\[
        |\E F-1/2-A\|\mu\|^2|\le b A .
\]
The mean under independent fair signs is $1/2$.
\end{lemma}
\begin{proof}
Write $\varphi$ for standard Gaussian measure. The law of $YX$ has
density $1+f$ relative to $\varphi$, with $f$ odd and $|f|\le1$.
In fact $f$ is the odd part of the conditional sign mean. Draw a matrix
of iid $\cN(0,1/(C^2d))$ entries and project in Frobenius distance onto
the convex ball of matrices of operator norm at most $1/2$. Denote the
projection by $R$. It is nonexpansive, odd and equivariant under left and
right orthogonal transformations. Thus $\E R^\top R=c_d I_d$, where
$c_d$ is bounded above and below by positive absolute constants for a
fixed sufficiently large $C$. For the lower bound, a $1/4$-net of size
at most $9^d$ on each sphere and Gaussian tails bound the probability of
needing projection by $0.01$. The original squared Frobenius norm is at
least $d/(2C^2)$ with probability at least $1/12$ by the second moment
inequality.

Use one shared $R$ and fresh independent $G_i\sim\varphi$ to form
\[
       Z_i=R(Y_iX_i)+(I_d-RR^\top)^{1/2}G_i.
\]
Write $P$ for this mixed block law and $P_0=\varphi^{\otimes k}$ for
its null. We claim
\begin{equation}\label{eq:chis}
                 \|dP/dP_0-1\|_2\le C' k/\sqrt d .
\end{equation}
Given $R$, a single density is $1+f_R(z)$, where $f_R(z)$ averages
$f$ against $\cN(R^\top z,I_d-R^\top R)$ by Gaussian conditioning.
For an independent copy $S$ let $V=\langle f_R,f_S\rangle_{L^2(\varphi)}$.
This is the expectation of $f(U)f(U')$ on a centered Gaussian pair
with identity diagonal blocks and cross covariance $R^\top S$.
It has mean zero by oddness and symmetry of $R$.
As a function of the two projected matrices this expectation has
a universal Lipschitz constant in Frobenius norm. Indeed the covariance
eigenvalues lie in $[3/4,5/4]$. The Gaussian divergence formula and
$x-1-\log x\le C'(x-1)^2$ on $[3/5,5/3]$ bound KL by a constant
times squared Frobenius change in the covariance. Apply Pinsker's
inequality and the operator norm bounds to the cross covariance.

Gaussian Lipschitz concentration on the two original matrices gives
$\E\exp(kV)\le\exp(C''k^2/d)$, as can be seen directly.
For a smooth $L$-Lipschitz function $h$ on a standard Gaussian vector
$G$, first center by an independent copy $G'$ using Jensen. Write
$h(G)-h(G')$ as the integral of the derivative along
$G'\cos t+G\sin t$, $0\le t\le\pi/2$. Jensen for the uniform time
bounds the exponential moment at $s$ by $\exp(\pi^2s^2L^2/8)$, since
at each time the velocity is a standard Gaussian independent of the
position. Smoothing gives the Lipschitz case. Here scaling the entries
gives $L=O(1/\sqrt d)$. Independence within a row
now gives
\[
          1+\chi^2(P\Vert P_0)=\E_{R,S}(1+V)^k
                \le\exp(C''k^2/d),
\]
which proves \eqref{eq:chis}.

Put $U=(d\binom{k}{2})^{-1/2}\sum_{i<j} Z_i^\top Z_j$.
Under the null its mean is zero, its variance one and its fourth moment
bounded by an absolute constant. For the last claim diagonalize the
centered Gaussian quadratic form into independent multiples of
$G^2-1$ for standard normal $G$ and expand the fourth power.
Under $P$ its mean is $c_d\sqrt{\binom{k}{2}/d}\,\|\mu\|^2$.
Clip $U$ at $\pm L$ to obtain $U_L$. The change in the difference of
means is bounded by
\[
 \|U-U_L\|_{L^2(P_0)}\|dP/dP_0-1\|_2
              \le C'''k/(L\sqrt d).
\]
Choose a sufficiently large $L=L(b)$ and take the conditional mean
given the input of $1/2+(U_L-\E_0 U_L)/(4L)$. This is the desired score.
\end{proof}

\begin{lemma}\label{lem:pack}
Learning all homogeneous halfspaces under the standard Gaussian to
any fixed error $u<1/2$ at confidence $0.9$ requires $\Omega_u(d)$
examples, even with improper output.
\end{lemma}
\begin{proof}
For a fixed classifier $g$, its correlation with $\sign(w^\top X)$
is an odd Lipschitz function of the unit direction $w$, since the
disagreement probability of two such halfspaces is their angle divided
by $\pi$. Spherical concentration gives probability at most
$\exp(-c_ud)$ of correlation at least $1-2u$ for uniform $w$ in
sufficiently high dimension. Alternatively apply Gaussian concentration
to the radial extension outside the ball of radius $\sqrt d/2$,
extending inside by linear interpolation to zero, and use the
chi-square tail bound. Given the training features and seed there are
at most $2^n$ possible outputs. A union bound proves the result.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:sharp}]
For $a$ between the absolute cutoff of Section~\ref{sec:shift} and $1/8$,
take this halfspace class. A clean target has $\|\mu\|=\E|G|=\sqrt{2/\pi}$.
For any reset of mass at least $a$ and any unit $u$,
\[
 u^\top\mu_{\rm reset}\le\E(1-q)|u^\top X|
                     \le\sqrt{2/\pi}-c .
\]
Indeed choose $t>0$ with $\Pr(|G|\le t)$ at most half the cutoff.
At least half the marked mass lies above $t$ in absolute projection.
Lemma~\ref{lem:gaussian} with sufficiently small $b$ gives gap
$c'k/\sqrt d$, even ignoring the marks. Take
$d=\lfloor(c'k/\gamma)^2\rfloor$ and apply Lemma~\ref{lem:pack}
at error $1/4$.
\end{proof}

\begin{proof}[Sharpness in Theorem~\ref{th:agnostic}]
At $\beta=3/4$, correlation at least $\beta$ with the class in
Lemma~\ref{lem:pack} implies
$\|\mu\|\ge\sqrt{2/\pi}-\sqrt{2(1-\beta)}>0$.
Use Cauchy--Schwarz on the sign difference from a nearly maximizing
halfspace. Thus Lemma~\ref{lem:gaussian} gives a refuter of gap
$c k/\sqrt d$. As above, taking $d=\lfloor(ck/\gamma)^2\rfloor$
forces $\Omega(k^2/\gamma^2)$ observations on clean data.
A constant number of repetitions when $d=k^2$ also gives a refuter
with acceptance probabilities $2/3$ versus $1/3$.

To see why no smaller universal coefficient than $1/2$ is possible,
fix $0<t<\beta$. Use disjoint domains, indexed by $N$, with mass
$1-t$ on a visible atom and the remaining mass uniform on $N$ points.
Fix the label at every visible atom to $+1$ and allow all other
labelings independently. Under the promise the signed label restricted
to the atom has mean at least $\beta-t$, against zero under coins.
Hence a test of constant gap uses $O((\beta-t)^{-2})$ examples uniformly
in $N$. But independent target bits force expected error at least
$t(1-t/N)^n/2$ after $n$ samples. The floor is at least $t/2$.
Any uniform fixed-confidence bound strictly below it would amplify
by repetition and validation to contradict this expectation bound.
Let $t$ increase to $\beta$.
\end{proof}

\section{Ordinary Bayes noise tests}\label{sec:ordinary}

Fix $0<\eps\le1/16$. The forward inequality \eqref{eq:forward} follows by learning to
error $\eps/2$ and accepting if independent validation gives error
at most $3\eps/4$. Conditional on any training output, a law with
$b(Q)\ge\eps$ has validation mean at least $\eps$. Multiplicative
Chernoff bounds give the result with $O(1/\eps)$ validation examples.
Ignoring marks in a test for \eqref{eq:ordinary} gives
\eqref{eq:paired} at $a=2\eps$ with gap $1/3$. Theorem~\ref{th:sharp}
therefore gives \eqref{eq:global}.

We prove \eqref{eq:local} directly. Starting with a classifier of
error $A\eps$, a smoothed forecast can cost order
$A\eps\log(1/\eps)$ in log loss. In squared loss the same classifier
costs just $A\eps$. To use this smaller initial value we design an
alternative experiment in which all uncertain choices in the ratio
calculation have reference probabilities bounded away from zero and
one.

\subsection{Moving mass to the predicted label}

In this section use labels $0,1$. Fix the unknown clean law $Q$ and
a forecast $p(x)\in[0,1]$ of label one. Write $g$ for its threshold
classifier, $u=\min(p,1-p)$, $s=u/(1-u)$ and
\[
 R=L_Q(g),\qquad D=R-\E_Q[s(X)\ind_{\{Y=g(X)\}}].
\]
Fix $k=T(\eps)<\infty$. Coupling with label flips at rate $\eps$
gives $k\eps\ge1/3$. Put $c=1/4$ and $K=\lceil C_0 k\rceil$ for a
large absolute $C_0$. Transform each of $K$ original examples
independently into a retained example or an empty slot, using
Table~\ref{tab:channel}.

\begin{table}[ht]
\centering
\caption{Probabilities of emission conditional on the original example.
Every emission keeps the feature. The two emissions in the last cell
are disjoint choices. All remaining probability gives an empty slot.}
\label{tab:channel}
\begin{tabular}{lll}
\toprule
Input & Clean channel & Alternative channel\\
\midrule
$y=g(x)$ & $g(x)$ with probability $c$ & $g(x)$ with probability $c(1-s)$\\
$y\ne g(x)$ & $y$ with probability $c$ & $y$ and $g(x)$ each with probability $c$\\
\bottomrule
\end{tabular}
\end{table}

The retention probabilities are $c$ and $c(1+D)$. Among retained
examples the clean law is $Q$. The alternative has Bayes error
\begin{equation}\label{eq:retained}
                         b=R/(1+D)
\end{equation}
when retention is positive. Indeed the input label is a measurable
function of the feature, so on the mistake set the alternative is fair
and elsewhere it is deterministic. Conditional on the count, retained
examples in order are iid from the retained law.

Use the ordinary test on the first $k$ retained examples, assigning
score zero unless the count lies in $[k,cK+10\sqrt K]$. Denote this
new score by $F$.
\begin{lemma}\label{lem:retained}
For an absolute $c_0>0$, with $\sigma=c_0\sqrt{\eps/k}$,
\[
 R>\eps-\sigma\quad\Longrightarrow\quad
          \E_{\rm clean} F-\E_{\rm alt}F\ge1/6.
\]
\end{lemma}
\begin{proof}
Choose $c_0$ small enough that $\sigma\le\eps/8$ and then $C_0$
sufficiently large. The clean count passes with probability at least
$0.99$. If $D>80/\sqrt K$ the alternative passes with probability
below $0.01$ by the binomial variance bound. Otherwise
\eqref{eq:retained} gives $b\ge\eps-\sigma-80\eps/\sqrt K\ge\eps-2\sigma$.
If $b<\eps$, increase the probability of the fair part from $2b$
to $2\eps$, keeping the laws inside the two parts. This gives Bayes
error $\eps$ since the parts have disjoint feature supports. The squared
Hellinger distance (integrated squared difference of square roots)
is at most $C(\eps-b)^2/\eps$ by the two mixture weights. Thus the
$k$-sample TV distance is at most $2\sqrt C c_0$, below $1/20$
by choice of constants. Apply \eqref{eq:ordinary} to the new law
and use the conditional iid property. The count restriction can only
decrease alternative acceptance.
\end{proof}

\subsection{An update paid for by squared loss}

Disclose at each slot the original feature and a flag indicating that
the label opposite $g$ was emitted. These data have the same law in
both experiments. A flagged slot is fully specified. Otherwise the
remaining bit $J$ indicates whether $g$ was emitted or the slot is empty.
Under hypothetical labels drawn from $p$ both channels give
\[
 b_x=\Pr(J=1\mid x,\text{unflagged})=\frac{c(1-u)}{1-cu}
                                      \in[1/8,1/4].
\]
Indeed the flag probability is $cu$ and the probability of emitting
$g$ is $c(1-u)$ in both channels. Define a common reference keeping
the features and flags and generating the remaining bits independently
with these probabilities.

Compare the clean channel to the reference using $F$, and the alternative
channel to the reference using $1-F$. The two signed gaps sum to the
difference in Lemma~\ref{lem:retained}. In each comparison use the
prefix ratios with $\lambda=1/12$ on these $K$ slots.
At a flagged insertion the ratio is one. Otherwise it has the form
\[
                    1+(J-b_x)d_i(x),\qquad |d_i(x)|\le\lambda,
\]
by normalization and the difference of the two numerators.
Compute $d_i(x)$ with the query forced unflagged, evaluating both
possibilities for $J$.

For the chosen channel define, conditional on $x,y$,
\[
 a_y=\Pr(\text{unflagged},J=1\mid x,y)
               -b_x\Pr(\text{unflagged}\mid x,y),\qquad l=a_1-a_0 .
\]
Then $a_y=l(y-p)$ since its mean under the forecast is zero, and
$|l|\le2$. Conditional on $x,y$ and the other slots, the expected
log ratio over the inserted channel coins is at most
\begin{equation}\label{eq:square}
                    l(y-p)d_i-\kappa d_i^2,\qquad \kappa=1/256 .
\end{equation}
Indeed $\log(1+z)\le z-z^2/3$ in the range used. The insertion is
unflagged with probability at least $3/4$, and then
$|J-b_x|\ge1/8$. This supplies the uniform negative quadratic term.

With a new context of $K-1$ original examples update
\[
         p^+(x)=\left[p(x)+\eta\,\E(l d_i(x))\right]_{[0,1]},
                         \qquad \eta=\kappa/4.
\]
The finite average is over equal weights on the two comparisons, a
uniform insertion and the other slots' channel coins, with the context
fixed. By Jensen and clipping the decrease in squared loss against $y$
is at least $2\eta$ times the average expected log ratio, by
\eqref{eq:square} and $\eta^2 l^2\le2\eta\kappa$.
Integrating over the context and a new example, the average log ratio
is at least
\[
 \frac1K\big(\lambda/12-\lambda^2/2\big)=\frac1{288K}
\]
by Lemmas~\ref{lem:prefix} and~\ref{lem:retained} whenever
$R>\eps-\sigma$. Thus the population squared loss decreases in
conditional expectation by at least $c_2/k$ while the classifier is bad.

Run three independent initializers at error $A\eps$, starting a path
at each binary output. Conditional on successful initialization the
initial squared loss is at most $A\eps$. On each path take
$\lceil C_3 A\eps k\rceil$ steps and record all threshold classifiers,
including the initial one. Stopping the analysis at the first candidate
of error at most $\eps-\sigma$, nonnegativity of squared loss gives
conditional failure at most $0.1$ for large $C_3$. All three lists miss
with probability at most $0.2^3$. Validate at cutoff $\eps-\sigma/2$.
Bernstein at the two boundary probabilities and monotonicity of binomial
tails give failure at most $0.05$ with
\[
        O\big((\eps/\sigma^2)\log(2+A\eps k)\big)=O(A\eps k^2)
\]
independent examples. The contexts cost the same order. This proves
\eqref{eq:local}.

For $n(\eps)\asymp\eps^{-p}$ choose a fixed $A$ large enough to absorb
$3n(A\eps)$ into the left side. More generally the same conclusion
holds if $3n(A\eps)\le(1-c)n(\eps)$ eventually for some fixed $A,c>0$.
Every learnable fixed problem also satisfies
\[
             \liminf_{\eps\downarrow0}\frac{n(\eps)}{\eps T(\eps)^2}
             \le C'
\]
for an absolute $C'$. Otherwise \eqref{eq:local} with $A=16$ would
force $n(\eps)\le6n(16\eps)$ eventually. Iteration gives
$n(\eps)=O(\eps^{-\log_{16}6})$, in conflict with the assumed lower
bound on the ratio and $T(\eps)\ge1/(3\eps)$.

\subsection{Uniform all-labelings with unrestricted alternatives}\label{sec:uniform}

Let the clean marginal be uniform on $N$ points, with all labelings
allowed. Here $T$ is sensitive to which feature laws the alternative
can use.

\begin{proposition}\label{prop:uniform}
For $N\ge\eps^{-4/3}$,
$T(\eps)\asymp \sqrt N\,\eps^{-2/3}$. Uniformly over all $N$,
$n(\eps)=O(\eps T(\eps)^2)$.
\end{proposition}
\begin{proof}
For the lower bound let $f=\lceil N\eps^{2/3}\rceil/N$.
Choose a uniform subset $S$ of $fN$ points and give it total probability
$2\eps$ uniformly, with independent fair labels on each draw there.
Spread the remaining mass uniformly on the complement and label those
points by independent fixed fair bits. Every alternative has Bayes error
$\eps$. Compare with the clean mixture using independent fixed fair bits.
First replace the fresh bits on $S$ by fixed bits, at cost at most
$\binom{k}{2}(2\eps)^2/(fN)$ in TV by coupling until a repeat on $S$.
The resulting label kernel given the features is identical to the clean one.

The alternative feature densities relative to uniform are
$1-\alpha(\ind_S-f)$ with $\alpha=(f-2\eps)/(f(1-f))$.
For an independent copy $S'$ put $Z=|S\cap S'|$.
The feature mixture's chi-square divergence from uniform sampling,
plus one, is
\[
 \E(1+\alpha^2(Z/N-f^2))^k
       \le \exp\{Nf^2(\exp(t)-1-t)\},\qquad t=k\alpha^2/N .
\]
For the exponential moment, expand $(1+(\exp(t)-1))^Z$. The chance
that $j$ prescribed points of $S$ belong to $S'$ is at most $f^j$,
giving the binomial upper bound. At $k\le c\sqrt N\,\eps^{-2/3}$
we have $t=O(c)$ and the exponent is $O(c^2)$. Both TV costs together
are below $1/3$ for sufficiently small $c$.

For the upper bound let $p_i$ be the feature masses and
$d=N\sum_i p_i^2-1$. At $k=\lceil C\sqrt N\,\eps^{-2/3}\rceil$
reject if the empirical pair collision rate exceeds
$(1+\eps^{2/3}/2)/N$ or any point has conflicting labels.
The rate has mean $(1+d)/N$ and variance
\[
 O\left(\frac{1+d}{Nk^2}+
 \frac{d}{Nk}\left(\frac1N+\sqrt{d/N}\right)\right),
\]
by counting overlapping pairs and using
$\Var(p_X)\le(\max_i p_i)d/N$. Chebyshev gives small error under
uniform sampling and for $d\ge\eps^{2/3}$.

Otherwise at most $4N\eps^{2/3}$ points have $p_i<1/(2N)$.
Write $b_i$ for the smaller joint label mass. Poissonize to mean $k/2$.
If any $kb_i\ge10$ the conflict probability there exceeds $0.98$.
Else the sum of independent conflict probabilities is at least
$c'\sum_i kb_i\min(1,kp_i)$. If the light points carry half the noise,
Cauchy--Schwarz gives a lower bound of order $k^2\eps^2/(N\eps^{2/3})$
using $\min(1,kp_i)\ge kb_i/10$. Otherwise the lower bound is of order
$k\eps\min(1,k/N)$. Both suffice for large $C$. Subtract the Poisson
upper tail to return to $k$ observations.

Finally write $L=\log(1/\eps)$. Memorization gives $n(\eps)\le CNL$
by bounding the expected unseen mass. For $N\ge\eps^{-4/3}$ use the
lower bound just proved. For $NL\le1/\eps$ use $T(\eps)\ge1/(3\eps)$.
For $\eps^{-5/4}\le N<\eps^{-4/3}$ use the same hidden-set argument
with $k\le cN$. Both $N f^2$ and $N\eps^2/f$ are bounded, so
$T(\eps)\ge cN$ and $NL=O(\eps N^2)$. In the remaining range
$1/(\eps L)<N<\eps^{-5/4}$ take
\[
 k\le cNL,\qquad f=N^{-1}\lceil N(2\eps+N\eps^2 L^2)\rceil .
\]
The repeat cost is $O(c^2)$. For small $\eps$, $\alpha\le2$,
$t\le4cL$ and
\[
 N f^2\exp(t)=O\big((1/N+N\eps^2+N^3\eps^4L^4)\eps^{-4c}\big)=o(1)
\]
for $c<1/16$. Thus $T(\eps)\ge cNL$, which suffices since $\eps NL>1$.
Constants absorb $\eps$ bounded away from zero in the bounded-size
regimes.
\end{proof}

\section{All possible power exponents}\label{sec:region}

For $0<\eps\le1/16$, let $M(\eps)$ be the least length for \eqref{eq:paired} with
$a=2\eps,\gamma=1/3$. Then
\[
 \frac1{3\eps}\le M(\eps)\le T(\eps),\qquad
 n(\eps)\le C\eps M(\eps)^2\log(1/\eps).
\]
Together with \eqref{eq:forward}, these imply the two exponent
restrictions in Theorem~\ref{th:ordinary}, for both testing costs.
The use of limsups allows the learning and testing sequences to be
irregular. We construct examples in which the limits exist.

For any $p\ge0$ use disjoint domains indexed by $j\ge1$. Marginal $D_j$
places mass $1-w_j$ on a visible atom and mass $w_j=2^{-j}$ on a
uniform block. Set $d_j=\lceil w_j^{-p}\rceil$. In the first problem
the block has $d_j$ points and all labelings are allowed. In the
second it is $\mathbb F_2^{d_j}$ with all homogeneous linear parities.
The class chooses one local rule in every block independently and labels
every atom $+1$. Table~\ref{tab:rates} gives the rates.

\begin{table}[ht]
\centering
\caption{Costs for two fixed problems on countable domains as $\eps$ tends to zero.}
\label{tab:rates}
\begin{tabular}{lll}
\toprule
Block class & $n(\eps)$ & $M(\eps)\asymp T(\eps)$\\
\midrule
All labelings & $\Theta(\eps^{-1-p})$ & $\Theta(\eps^{-1-p/2})$\\
Linear parities & $\Theta(\eps^{-1-p})$ & $\Theta(\eps^{-1-p})$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Learning.}
The feature identifies its domain. If $w_j\le\eps$, use the constant
$+1$. Otherwise the chance of a consistent rule of error greater than
$\eps$ is at most $2^{d_j}\exp(-n\eps)$ by a union bound on that domain.
For the lower bounds choose $8\eps\le w_j<16\eps$. A successful learner
must have block error at most $1/8$. At $n\le d_j/(8w_j)$ a uniform
random local rule forces mean block error at least $7/16$ in the first
problem by unseen points. In the second, a uniform parity is fair on
queries outside the span of the sampled block vectors conditional on
the data. With probability at least $3/4$ there are at most $d_j/2$
such observations and then mean block error is at least
$(1-2^{-d_j/2})/2$. For $p>0$ this contradicts confidence $0.9$ for
small $\eps$. When $p=0$, with probability at least $7/8$ there is no
block observation and the conditional mean error is at least $1/4$.
The product $7/32$ exceeds $0.9/8+0.1$.

\paragraph{Impossibility even with disclosed marks.}
On the selected domain mark the whole block and mix uniformly over
its rules. The real and reset mixtures agree conditional on the features
when the sampled block points are distinct in the first problem, or
linearly independent in the second. In the first problem the TV distance
is at most $\binom{k}{2}w_j^2/d_j$. In the second it is at most the
probability of more than $d_j/2$ block observations plus
$\sum_{i=0}^{\lfloor d_j/2\rfloor-1}2^{i-d_j}$. For $p>0$ this is below
$1/3$ at $k\le c d_j/w_j$ for small $c,\eps$. For $p=0$ use the bound
$k w_j$ on seeing any block observation. A paired gap survives averaging,
so these are lower bounds for $M$.

\paragraph{Tests against arbitrary marginals.}
The parity upper bound follows from learning. For the first problem
use the first feature to select a domain, testing only the remaining
examples. If $w_j\le\eps/4$ test the constant $+1$ at cutoff $\eps/2$
using $O(1/\eps)$ observations. Otherwise map every feature outside the
selected domain to its atom, retaining labels. The new domain has size
$N=d_j+1\le 2+(4/\eps)^p$. Bayes error cannot decrease because every
rule on the new domain induces a rule on the old one.

Accept if no point has conflicting labels. Acceptance is certain on
clean rows in this branch. For the alternative, Poissonize to mean
$m/2$. At point $i$ the conflict probability is at least
$(1-\exp(-mb_i/2))^2$ with $b_i$ as in Section~\ref{sec:uniform}.
If some $mb_i\ge10$ this suffices. Otherwise the sum of conflict
probabilities is at least $c m^2\eps^2/N$. Independence and the Poisson
upper tail give the result at $m\ge C\sqrt N/\eps$.

\paragraph{Intermediate rates.}
For a desired pair $(\alpha,\theta)$ in the interval of
Theorem~\ref{th:ordinary}, take the disjoint union of the first problem
with $p=\alpha-1$ and the second with $p=\theta-1$. Each marginal
selects one component, and concepts vary independently. Restriction
gives the larger of the lower bounds. For the upper bounds use the first
feature to select the component, coarsening outside features as above
for the subsequent test. The two resulting exponents are $\alpha$ and
$\theta$, completing Theorem~\ref{th:ordinary}.

\section{A separate oracle reduction}\label{sec:explicit}

We give an explicit alternative to the separation argument. The key is
to estimate the gap at a sequence of forecasts that can all be computed
before the estimating batch is drawn. Along the sequence, low test
advantage certifies a useful calibration direction whenever classification
is still poor.

\begin{proposition}\label{prop:oracle}
Take $0<\gamma\le1$. Under \eqref{eq:paired} with $0<a\le1$ put $B_Q=a/2$, $s=\gamma/(32k)$. Under
\eqref{eq:refuter} with $0<\beta<1$ put $B_Q=\opt(Q)+\beta/2$ and
$s=(1-\beta)\gamma/(16k)$. In the respective models error at most
$B_Q-s/2$ with probability $0.9$ can be attained with
\[
 O\left(\left(\frac{k^2}{\gamma^4}+s^{-2}\right)
             \log\frac{2k}{s\gamma}\right)
\]
examples. Given a Boolean test with a replayable random tape and rational parameters,
there is a randomized implementation with polynomial overhead in
$k,1/s,1/\gamma$ and the parameter bit lengths, counting evaluations of the test and ordinary bit operations. The
overhead also depends polynomially on the tape length. We assume
ordinary access to examples and allow the learner to supply a tape.
\end{proposition}
\begin{proof}
For a forecast $p$ use \eqref{eq:q} and let $G_p$ be the resulting gap,
including the unmarked postprocessing for the refuter. In either case
\begin{equation}\label{eq:path}
 G_p<3\gamma/4\quad\Longrightarrow\quad
 \E_Q d_Y\ge 2(L_Q(g)-B_Q)+4s .
\end{equation}
For the marked test, if the mass is within $\gamma/(8k)$ below $a$,
raising it to $a$ changes the gap by at most $\gamma/4$ by coupling.
Use \eqref{eq:binary}. For the refuter use the mixing argument of
Section~\ref{sec:last} for the single forecast.

Start from uniform probabilities. Use at most
$T=\lceil 128 k/\gamma^2\rceil$ rounds. At the start of a round, generate
a path $p^0=p,\ldots,p^J$ by
\[
 p^{j+1}_y(x)=p^j_y(x)(1+(s/2)d^j_y(x)),\qquad
                 J=\lceil\gamma^2/(ks^2)\rceil ,
\]
where $d^j$ is computed at $p^j$. These are probability vectors.
Record the $J$ threshold classifiers for $j<J$. With one fresh batch
of $O(\gamma^{-2}\log(2JT))$ independent $k$-blocks estimate all $J$
gaps to within $\gamma/8$. Generate or average the two score experiments
from the ordinary labeled examples. Conditional Hoeffding and a union
bound give simultaneous accuracy over all rounds except with probability
at most $0.01$.

At the first estimate at least $5\gamma/8$, apply Lemma~\ref{lem:step}
to that forecast using an independent context and $\lambda=\gamma/2$.
If there is no such estimate, take $p^J$. This defines the next round.

Stop the analysis before advancing any round with a failed estimate or a
recorded rule of risk at most $B_Q-s$. Otherwise at every bypassed step
\eqref{eq:path} gives $\E_Q d^j_Y\ge s$.
The inequality $\log(1+z)\ge z-z^2$ gives a decrease of at least
$s^2/4$ in log loss. If the whole path is bypassed the decrease is at
least $\gamma^2/(4k)$. A selected step has gap at least $\gamma/2$
and gives expected decrease $\gamma^2/(8k)$ after the bypassed steps.
The event of advancing is determined before this last context. Thus
nonnegativity and the initial potential $\log 2$ bound the expected
number of advances by $8k\log 2/\gamma^2$. The probability of advancing
all rounds is below $0.05$. Validation to accuracy $s/4$ on
$O(s^{-2}\log(2JT))$ fresh examples gives the result. Exact averages
here give a deterministic learner.

For the oracle implementation, use independent tapes for the pilot
simulations and average the resulting score differences. Sample one
insertion and the other
marks. For a forced mark estimate both prefix means $A_+,A_-$ by
$R=\lceil(128k/\gamma)^2\rceil$ independent completions each, including
any random postprocessing and oracle coins. Use the same two estimates
in the numerators and the denominator
$1+\lambda(\widehat A_++\widehat A_-)/2$. This keeps exact normalization.
For an unmarked insertion the ratio is one. The expected log gain
relative to using exact prefix means for that insertion changes by at
most $2\lambda/\sqrt R$ by the variance bound and Lipschitz continuity
of $\log(1+\lambda x)$ on $[0,1]$. Jensen in the proof of
Lemma~\ref{lem:step} still gives the same lower bound before this
error when the insertion and marks are sampled. Thus a selected step
gives expected decrease at least $\gamma^2/(16k)$.

Store the update coins, including the test tapes, as part of the rule. Cache the old forecast on
the context points, so one query needs only one evaluation of the
preceding forecast at that query. After each elementary update mix in
a dyadic fraction $\xi$ of the uniform law and round on a dyadic mesh
of size at most $\xi/4$, preserving the sum. Each coordinate remains
at least $1-\xi$ times the ideal coordinate and the log penalty is at
most $2\xi$. Choose $\xi$ comparable to and at most
$\min(s^2,\gamma^2/k)/1024$. Recompute \eqref{eq:q} from the rounded
forecast. Thus ties or threshold changes do not accumulate approximation
errors in \eqref{eq:path}.

For a fixed random-bit budget, approximate internal biased coins by
dyadic ones so that the sum of their errors is below $\gamma/64$ per
pilot block and below $\gamma^2/(1024k)$ per selected update at a fixed
query. This costs logarithmically many bits per coin in the number of
coins and the inverse error. A coupling and the bound $\log 2$ on
absolute log ratios control the cost in expectation at each query.
Use pilot sampling tolerance $\gamma/16$ and increase the round cap
by a constant factor. Both types of steps retain a constant fraction of
their drift. The computation and stored random bits are polynomial.
\end{proof}

\section{Questions}

The local inequality \eqref{eq:local} leaves a specific possibility
for a separation in the ordinary problem. Could there be scales where
$n(\eps)$ is large compared with $\eps T(\eps)^2$, but remains
comparable to $n(A\eps)$ for every fixed $A>1$? The uniform example
and all fixed positive power rates are excluded. A second question
is whether the oracle reduction can attain the statistical bounds
of Theorems~\ref{th:sharp} and~\ref{th:agnostic}. The prediction budget
uses a mixture selected by separation even when evaluating a test is
inexpensive.

\appendix
\section{Noisy decision problems with finite outcomes}\label{sec:finite}

The obstruction of Theorem~\ref{th:floor} has a version for arbitrary
sets of joint laws. Let the outcome and action sets $\YY,\cA$ be finite
and nonempty, with loss $\ell:\cA\times\YY\to[0,1]$. A row consists
of a joint law $Q$ and a scalar benchmark $b_Q\in[0,1]$. The collection
of rows is arbitrary and nonempty. The risk of a measurable rule is
$L_Q(g)=\E_Q\ell(g(X),Y)$, and we use excess $L_Q(g)-b_Q$.
Write
\[
                    H(v)=\min_{a\in\cA}\langle v,\ell(a,\cdot)\rangle
\]
for a probability vector $v$ on $\YY$. In the simplex consider, for
each action, the polytope where that action minimizes expected loss.
Let $\cV$ be the union of the vertices of these polytopes.

Attach a mark $v\in\cV$ by any measurable randomized channel given
$(X,Y)$. The reset keeps $(X,v)$ and redraws the label from $v$.
For a real number $t$, restrict to marked rows satisfying
\begin{equation}\label{eq:cost}
                         \E H(v)\ge b_Q+t.
\end{equation}
As in Definition~\ref{def:hidden}, form tables retaining the partition
cell, mark word and label word.

\begin{theorem}\label{th:finite}
The asymptotic minimax excess is the supremum of $t$ such that at every
block length and finite measurable partition of the feature tuple,
a common finite mixture of rows satisfying \eqref{eq:cost} makes the
two tables arbitrarily close in TV. Expected and uniform high-confidence
floors agree.
\end{theorem}
\begin{proof}
At $t=-1$ every row permits the mark $v=\delta_Y$. Each point mass
is a vertex of every optimality polytope containing it. This gives identical
tables. A learner of worst expected excess below $t$, scored by one minus
its loss at a fresh observation, gives a positive paired gap. In the
reset experiment the risk is at least the cost even if the query mark
is disclosed. Rounding as in Lemma~\ref{lem:separate} proves the
lower bound. If the table condition fails, separation gives a paired
test with gap $\gamma>0$ of some length $k$. In case there are no
eligible rows take any score and $\gamma=1$.

Let $p=p(x)$ be a positive forecast. Choose a minimizing action $g_p$
and decompose $p=\sum_v w_v v$ inside its optimality polytope.
A fixed triangulation and finite tie breaking give measurable weights.
Set
\[
 K_x(v\mid y)=w_v v_y/p_y,\qquad
 d_y(x)=\ell(g_p(x),y)-\sum_v K_x(v\mid y) H(v).
\]
Under $p$ the conditional label law given $v$ is exactly $v$, and
$\sum_y p_y d_y=0$ because $g_p$ minimizes at every vertex used.
If the gap on this channel is below $3\gamma/4$, \eqref{eq:cost} fails
and $\E_Q d_Y>L_Q(g_p)-b_Q-t$.

For clarity, the analogue of Lemma~\ref{lem:step} uses the multiplier
$\E_{i,v_{-i}}\sum_v K_x(v\mid y)R_i(v,y)$ with the insertion mark
forced to $v$ in the ratio. Its normalization follows from
$p_y K_x(v\mid y)=w_v v_y$, and Jensen and
Lemma~\ref{lem:prefix} give exactly the same log-loss bound.
Apply the path argument of Proposition~\ref{prop:oracle} with
$B_Q=b_Q+t+\eps$ and $s=\eps/2$ for $0<\eps\le1/4$. When no rule
of risk at most $B_Q-s$ has been recorded, every bypassed step has
$\E_Q d_Y\ge s$. The rest of the drift proof is unchanged, starting
at log loss $\log|\YY|$ and allowing a factor $1+\log|\YY|$ in the
round cap. Independent repetition and validation give excess at most
$t+\eps$ with arbitrarily high confidence. Boundedness gives the
expected bound as well.
\end{proof}

For multiclass zero-one loss, $\cV$ consists of the uniforms on
nonempty label sets $S$, with cost $1-1/|S|$. Indeed, sorting coordinates
$p_1\ge\cdots\ge p_d$ puts weight $j(p_j-p_{j+1})$ on the uniform
law on the first $j$ labels, with $p_{d+1}=0$. Choose any specified
maximizer first. Each of these uniforms is extreme in the polytope
where the first label maximizes, by the zero coordinates and the top
ties. The marks can thus be lists, and the reset draws independently
and uniformly within the respective lists.

\section{Multi-sample outcome indistinguishability}\label{sec:oi}

Here a learner tries to satisfy a family of tests rather than using a
successful test to learn a classifier. The same prediction budget applies,
with additional information needed to specify the displayed predictions
at the other observations.

For a joint law $Q$ and a forecast $p$ on a finite label alphabet,
let $Q_p$ keep the marginal and draw labels from $p(X)$. Each of $M$
measurable scores in $[0,1]$ receives $k$ iid triples $(X,Y,p(X))$
from either law. Let $G(p)$ be the maximum absolute difference of
expectations. This is multi-sample sample-access outcome
indistinguishability (OI) \cite{DKRRY,RY}.
Binary labels are identified with $0,1$, and the displayed prediction
then means the probability of one.

\begin{theorem}\label{th:oi}
For binary labels and $0<\tau<1/2$, a deterministic learner achieves
$G(p)\le\tau$ with probability at least $0.9$ on every law using
\begin{equation}\label{eq:oirate}
 O\left(\frac{k^2}{\tau^2}\log(2M)
                 \min\left\{\tau^{-2},\log\frac{\euler k\log(2M)}{\tau}\right\}
   \right)
\end{equation}
observations. A single Boolean test can require $\Omega(k^2/\tau^2)$
observations for $k\ge3$ and sufficiently small $\tau$. If changing
one displayed probability by $z$ changes the score by at most $L|z|$,
another sufficient bound is
\begin{equation}\label{eq:oireg}
 O\left(\frac{k^2}{\tau^2}
       [\log(2M)+k\log(2+k(1+L))]\right).
\end{equation}
\end{theorem}

\subsection{A finite counterexample and the small-tolerance lower bound}

The displayed bound in Rothblum and Yona \cite[Theorem 2.8]{RY}
is linear in $k$ at fixed tolerance, confidence and number of tests.
Under their Definitions 2.6--2.7, the following two deterministic tests
already require a quadratic dependence. This concerns the general OI
sample bound. The quadratic replacement still gives polynomial sample
complexity in their multi-group reduction when its test parameters
are polynomially bounded. The hybrid in \cite[Section 2.2]{DKRRY}
uses single-sample tolerance divided by the block length.

Use $N=\binom k2$ equiprobable points, $k\ge3$, and any deterministic
labeling. The first test accepts if two occurrences of a point bear
conflicting labels. The second accepts if the first label differs from
the threshold prediction $g_p$. Put
$b=N^{-1}\sum_x\min(p(x),1-p(x))$.
In the modeled block let $Z$ count conflicting pairs and $W$ count
all equal-point pairs. Then
\[
             \E Z=N^{-1}\sum_x2p(x)(1-p(x))\ge b,
                \qquad \E Z^2\le\E W^2\le2 ,
\]
since pair-collision indicators are pairwise independent and
$\E W=1$. In the real block $Z=0$. Thus OI for the first test forces
$b\le\sqrt{2\tau}$ by Cauchy--Schwarz. The second test gives
$L_Q(g_p)\le\sqrt{2\tau}+\tau$. At $\tau=1/128$ this is below $1/6$.
With at most $N/4$ examples, independent fair target bits force
mean error at least $3/8$ by unseen points, contradicting confidence
$0.9$. These same test rules can be used on one countable domain at
every length.

For the stronger lower bound take the Gaussian halfspaces of
Lemma~\ref{lem:pack}. On each triple generate a sign of mean $z_y$
from \eqref{eq:q} in sign notation, taking $z_y=y$ if $p_y=0$.
Apply Lemma~\ref{lem:gaussian} to these signs. Under modeled labels
the signs are fair. Under a true halfspace the component of their first
moment in the normal direction $w$ is $\E[|w^\top X|q_Y]$.
If the threshold rule errs on at least $1/4$, this is bounded below
by a positive constant, by discarding small projections as in
Section~\ref{sec:gauss}. Thus with $d$ of order $(k/\tau)^2$ and
sufficiently small constant, OI forces error below $1/4$.
The score averaged over its coins is coordinatewise $2$-Lipschitz
in the displayed probabilities, since the synthetic sign probabilities
are constant or half an affine transform of an odds ratio with derivative
bounded by four. For a deterministic Boolean test instead reserve one
triple and use the Gaussian CDF of its first feature coordinate as an
independent uniform variable to compare with the score on the other
$k-1$ triples. Apply Lemma~\ref{lem:pack}.

\subsection{A direct upper bound}

For $d\ge2$ outcomes the direct method uses
$O(k^2\log d\,\log(2M)/\tau^4)$ examples. Include complementary tests
so the largest signed gap equals $G(p)$. Use the trivial side variable
given the feature, with reference probabilities $p(x)$.
At the current $p$ estimate all signed gaps on
$O(\tau^{-2}\log(2M))$ independent $k$-blocks with mean maximum
absolute estimation error at most $\tau/32$, by integrating Hoeffding
tails. The maximizing estimate has expected true gap at least
$G(p)-\tau/16$ conditional on $p$.

Apply the log-loss step of Appendix~\ref{sec:finite} on an independent
context with $\lambda=\tau/4$, here with the single reference law at
each $x$ equal to the forecast itself. From the uniform forecast,
summing over $T=\lceil64 k\log d/\tau^2\rceil$ rounds gives
\[
 \frac1T\sum_{t<T}\E G(p_t)\le
 \frac{k\log d}{\lambda T}+\frac{\tau}{16}+\frac{\lambda}{2}
 \le\frac{\tau}{4}.
\]
With probability at least $1/2$ the list contains a forecast with
discrepancy at most $\tau/2$. Repeat a constant number of times and
select by minimizing the maximum absolute empirical gap on a common
fresh validation sample. Accuracy $\tau/4$ for all estimates costs
$O(k\tau^{-2}\log(2MT))$ observations, within the claimed bound.

\subsection{Preparing a family of forecasts}\label{sec:pilot}

For the second term of \eqref{eq:oirate} take binary labels. Unlike
the direct method, we will first generate a distribution of predictions
at each feature. The final output has to display the same number on
every occurrence of a feature. We use a pilot and a partition into cells,
following the general rounding strategy of Noarov and Roth
\cite[Sections 3--6]{NR} for single-sample objectives. Here other slots
of the test also observe the rounded forecasts.

We can work with features in $[0,1]$. Each test uses only countably
many generating feature sets. Indeed the sets using countably many generators
form a sigma field containing all generating rectangles. Apply this
to rational level sets of the scores. Encode membership in the union
of the resulting countable families by a ternary sequence of digits
$0,2$. Each test factors through this encoding as a Borel function,
by expressing its level sets as inverse images. We can work on the
pushforward and pull back the resulting forecast. Write
$\mu(x)=Q(Y=1\mid X=x)$.

Fix a row functional as in Section~\ref{sec:budget}. Use $n\ge3$ pilot
observations followed by $n$ more, and take the $n$ forecasts for
$n\le t<2n$. Choose them within $\xi=n^{-30}$ of $H_t$ on one common
grid $\cV$ of $O(n^{32})$ probabilities in $(0,1)$. Indeed first
approximate the infimum, mix in $\xi/4$ of the uniform law and round
on a mesh at most $\xi/16$. This increases loss pointwise by less than
$\xi/2$. For every measurable $f\in[-1,1]$ of the past and query feature,
\begin{equation}\label{eq:weak}
                 |\E f(Y-p_t)|\le2\sqrt\xi .
\end{equation}
Multiply the probabilities by $1\pm\sqrt\xi f(y-p_t)$ and use near
optimality and $\log(1+z)\ge z-z^2$. The query is independent given the
row, so $Y$ may be replaced by $\mu$. In particular, the tangent inequality
for a convex function of $p_t$ with bounded measurable subgradient
allows its expectation to be upper bounded by the corresponding
expectation at $\mu$, plus $2\sqrt\xi$ times the subgradient bound.
The convex function itself may depend on the past and query feature.

Partition the line into singleton pilot features and the intervening
gaps, including both exterior intervals. Write $w_c$ for the mass of
a cell, $l_x$ for the number of pilot occurrences and $\widehat p_x$
for the positive fraction at an observed $x$. On a singleton put
$b_x=\min(1,\sqrt{C\log n/(l_x+1)})$ and elsewhere put $b_x=1$.
Write $h^2(u,v)=(\sqrt u-\sqrt v)^2+(\sqrt{1-u}-\sqrt{1-v})^2$.

\begin{lemma}\label{lem:pilot}
The pilot satisfies
\begin{align}
 \E\sum_{c\ {\rm gap}} w_c^2&\le 2/(n+2),&
 \E\sum_{x\ {\rm singleton}} w_x^2 b_x^2&=O(\log n/n),\label{eq:cells}\\
 \E\sum_{x\ {\rm singleton}}w_x^2 h^2(\mu(x),p_t(x))&=O(1/n)
                       &&(n\le t<2n).\label{eq:heavy}
\end{align}
The expected total singleton mass with $|\mu-\widehat p|>b_x$
or $\max_t|p_t-\widehat p|>2b_x$ is $O(n^{-8})$.
\end{lemma}
\begin{proof}
Two new features in a common gap are adjacent in the ordered sample
after independent tie breaking. For a fixed atom of mass $w$ use
$\E[1/(l_x+1)]\le1/((n+1)w)$ and sum with weights $w^2$ over atoms.
Non-atoms have zero singleton weight. This proves \eqref{eq:cells}.
Conditional on pilot features, Hoeffding bounds the chance of
$|\mu-\widehat p|>b_x$ by $O(n^{-12})$ at an observed feature for
large $C$. Transfer $(|p_t-\widehat p|-b_x)_+$ by \eqref{eq:weak}
with the singleton indicator, divide by the lower bound $n^{-1/2}$
on $b_x$, and sum over times.

For \eqref{eq:heavy}, atoms with $l_x<nw_x/2$ contribute $O(1/n)$
by binomial tails and $h^2\le2$, using
$\sum_x w_x^2\exp(-cnw_x)\le C/n$. Else replace one factor $w_x$
by $2l_x/n$ and insert $\widehat p_x$ by the squared triangle
inequality. Conditional on the pilot features the expected
$h^2(\mu,\widehat p_x)$ is at most $1/l_x$, by bounding each squared
root difference by squared difference divided by the corresponding
true probability and treating deterministic endpoints directly.
For $h^2(p_t,\widehat p_x)$ transfer to $\mu$ by \eqref{eq:weak}
with weight $l_x/n$. First replace the first argument $u$ by
$(1-n^{-4})u+n^{-4}/2$, changing squared distances by $O(n^{-2})$
uniformly and bounding subgradients by $O(n^2)$.
\end{proof}

\subsection{Encoding the other slots}

Include complements. Fix one insertion and let $U$ be the other $k-1$
labeled observations, called anchors. For each signed choice $F$ and
vector $v\in\cV^{k-1}$ of anchor predictions, compute the prefix ratio
using real prefix labels and suffix labels drawn from their displayed
predictions. For an insertion at $x$ with displayed probability $p$ denote
its two log ratios by $L_y$. Then
\[
  |L_y|\le\lambda,\qquad
  m_i=\E_{\Ber(\mu)} L_y=-D_i+(\mu-p)(L_1-L_0),\qquad
  D_i=-\E_{\Ber(p)}L_y\ge0 ,
\]
where $0<\lambda\le1/4$. We use the further bound
\begin{equation}\label{eq:omit}
                           m_i\le C h^2(\mu,p).
\end{equation}
Indeed, setting $z_y=\exp(L_y)-1$ gives $|z_y|\le1/4$ and
$\E_{\Ber(p)}z_y=0$. Thus
$m_i\le\sum_y(\mu_y-p_y)z_y-c\sum_y\mu_y z_y^2$ in vector notation.
Expand $\mu_y-p_y=2\sqrt{\mu_y}(\sqrt{\mu_y}-\sqrt{p_y})
-(\sqrt{\mu_y}-\sqrt{p_y})^2$ and apply Cauchy--Schwarz.

In each comparison use $p=p_t(x)$ and replace the multiplier by one
if the query cell contains an anchor, or if it is a singleton with
$D_i>6\lambda b_x$. Both decisions are predictable. Write $m'_i$ for
the conditional mean log ratio after this replacement.
For a singleton with $|\mu-\widehat p|\le b_x$ and
$|p-\widehat p|\le2b_x$, the second omission only drops a nonpositive
gain and $|m'_i|\le12\lambda b_x$. On gap cells $|m'_i|\le\lambda$.

For a completed stream $S$, let $P_x$ be the uniform mixture on the
$n$ displayed values $p_t(x)$. Write
\[
 C_i(S,U,Q;P)=\max_{F,v}\int\sum_{p\in\cV}P_x(p)
                m'_i(x,p,F,v,U)\,dQ_X(x),
\]
including a zero comparison. The menu has size at most
$1+2M|\cV|^{k-1}$. Lemma~\ref{lem:budget} with uniform weights gives
\begin{equation}\label{eq:menu}
                 \E C_i\le C[k\log n+\log(2M)]/n.
\end{equation}
For each fixed index the forecast at the query can change with time.
The vector of anchor values in that index stays fixed. The maximum
allows it to be specified using the completed stream.

\subsection{One function for all queries}

In each cell use one independent uniform seed. At $x$ take the inverse
CDF of $P_x$ at the seed of its cell. Call the resulting forecast $p$.
For fixed $S,Q,U$ condition on the seeds of all cells containing
anchors. This fixes $v$. Everywhere else the seeds are still independent.
For each signed choice the conditional mean of the integral of $m'_i$
is bounded above by $C_i$. For cells containing anchors the integrand
is zero, which is essential to this assertion.

Call a singleton prediction exceptional if either confidence condition
preceding \eqref{eq:menu} fails. Split off exceptional predictions
inside the integral. Their expected absolute contribution on either
side of the centering is at most $\lambda$ times their expected mass.
For the remaining terms the expected maximum over $2M$ choices of the
centered cell sums is at most
\begin{equation}\label{eq:round}
 C\lambda\sqrt{\log(2M)}
 \left(\sum_{c\ {\rm gap}}w_c^2+
        \sum_{x\ {\rm singleton}}w_x^2 b_x^2\right)^{1/2},
\end{equation}
by the exponential moment bound for independent bounded variables.
Restoring the omission for large $D_i$ costs at most $\lambda$ times
the exceptional mass. On gap cells containing an anchor the mean cost
of restoration is at most
$\lambda(k-1)\E\sum_{c\ {\rm gap}}w_c^2$.
On singleton anchor cells use \eqref{eq:omit} and \eqref{eq:heavy} to
bound the mean cost by $O(k/n)$ since each cell is hit with probability
at most $(k-1)w_x$ independently of the rounding seeds.

For each realized function choose the maximizing signed test and apply
Lemma~\ref{lem:prefix} with the modeled distribution as reference.
Taking the maximum separately inside each anchor integral, then using
\eqref{eq:menu}, \eqref{eq:round} and Lemma~\ref{lem:pilot}, gives
\begin{equation}\label{eq:oiend}
 \E G(p)\le\frac{\lambda}{2}
  +C\frac{k(k\log n+\log(2M))}{n\lambda}
  +Ck\sqrt{\frac{\log(2M)\log n}{n}}.
\end{equation}
Choose $\lambda=c\tau$ for sufficiently small $c$ and $n$ a sufficiently
large multiple of the second bound in \eqref{eq:oirate}. This makes
the right side an arbitrarily small fixed fraction of $\tau$.

\paragraph{Uniformity over the row.}
Perform separation \emph{before} rounding. For a kernel on the common
grid integrate the sum of the following terms over the stream.
\begin{itemize}
\item $\sum_i\E_U C_i/\lambda$,
\item $C k^2/\lambda$ times
$\sum_{x\ {\rm singleton}} w_x^2 \E_{p\sim P_x}h^2(\mu(x),p)$,
\item $Ck$ times the singleton mass of exceptional predictions, averaging
over $p\sim P_x$.
\end{itemize}
Take the sum with a sufficiently large absolute $C$. It is a bounded
row function convex in the kernel. For each row functional the preceding
estimates make its average as small a fixed fraction of $\tau$ as desired.
Separation as in Lemma~\ref{lem:uniform} gives a finite mixture with
uniformly small costs. Average the kernels with these weights.
Convexity preserves the bounds. The estimates of gap masses and
confidence radii in \eqref{eq:cells} hold separately on every row.
Thus the rounding argument gives the desired bound on expected
discrepancy uniformly, using at most $2d+1$ seeds if there are $d$
distinct pilot features.

\paragraph{Removing the training seed.}
If $d\ge2$, use $B$ groups of $100B$ independent additional blocks of
$n$ features each, with $B$ a sufficiently large absolute integer.
In each group select the first block with at least $d$ distinct
features. By exchangeability with the pilot, failure in one group has
probability at most $1/(100B+1)$, giving total failure below $0.01$.
Conditional on all these multisets and the training stream, each
selected ordering has independent uniform rank among at least
$n!/(n-d+1)!\ge n^{(d-1)/2}$ permutations for large $n$. The first
bound is minimized by one large multiplicity and $d-1$ singletons.
For the second use the geometric mean of the largest $d-1$ integers
up to $n$, at least $(n!)^{1/n}$.
Combine the ranks by mixed radix and reduce modulo $(n^{50})^{2d+1}$.
For large absolute $B$ the result is within TV $n^{-5}$ of independent
seeds of mesh $n^{-50}$, since the combined range has size at least
$n^{B(d-1)/2}$. Inverse CDF sampling on this mesh changes expected
discrepancies by $O(k|\cV|n^{-50})$ by coupling at the queried points,
uniformly over the tests. One may use an arbitrary output on failure.

If $d=1$, use the empirical mean at the single feature, arbitrary
elsewhere. The probability all pilot features agree at an atom of mass
below $1-C/n$ is at most $(1-C/n)^{n-1}$. Conditional on a pilot
consisting of a larger atom, the mean squared Hellinger distance at that
atom is at most $1/n$. The outside mass contributes $O(1/n)$ to the
squared distance of the laws. Block TV is at most $\sqrt k$ times
single-observation Hellinger distance. Choose $C$ large and then the
sample constant large. Markov's inequality together with
\eqref{eq:oiend} proves the stated confidence. All operations defining
the final rule are measurable, including the finite sorting of features.

\subsection{Bounded sensitivity to displayed probabilities}

We prove \eqref{eq:oireg}. For a fixed insertion use the difference
$D_{F,v}(x,p,U)$ of the two score values at labels one and zero,
keeping the true prefix and averaging the modeled suffix.
It is bounded by one in absolute value and
\[
 \|D_{F,v}-D_{F,w}\|_\infty\le 2k(1+L)\|v-w\|_\infty
\]
by coupling the suffixes. In the additive hybrid the exact contribution
is $(\mu-p)D_{F,v}$. Omit cells containing anchors throughout the
predictable comparisons.

For $N$ predictable coefficients $|d_{t,j}(x)|\le B$, use multipliers
$1\pm\zeta(y-p_t)d_{t,j}/B$ in Lemma~\ref{lem:budget}, with
$\zeta=\min(1/2,\sqrt{(k+\log(2N))/n})$. The expected maximum absolute
population correlation with $Y-p_t$, averaged over times, is at most
$CB\sqrt{(k+\log(2N))/n}$. Use $\log(1+z)\ge z-z^2$ and the trivial
bound $B$ when the square root is large.

Approximate $v$ on nested dyadic grids of mesh at most
$2^{-j}/(4k(1+L))$ for $j\ge0$, starting with the coarsest such dyadic
mesh and halving at each step. Use the preceding estimate first on
the initial grid, then on differences from the coarser parent.
At level $j\ge1$ the envelope is $C2^{-j}$ and the log menu size
is bounded by $\log(2M)+Ck(j+\log(2+k(1+L)))$.
Summing gives $C\sqrt{A/n}$ per insertion for the expected supremum
over $F,v$, with $A=\log(2M)+k\log(2+k(1+L))$. Stop at mesh at most
$1/(4nk(1+L))$ and add $1/n$ for the uniform remainder.
Only finite operations with the row functional are needed.

For rounding put
$s_c=\int_c\E_{p\sim P_x}(\mu(x)-p)^2\,dQ_X(x)$.
We have $\E\sum_c w_c s_c=O(1/n)$ by \eqref{eq:heavy}, the gap
estimate in \eqref{eq:cells} and $(\mu-p)^2\le h^2(\mu,p)$.
Restoring the omitted cells costs $O(\sqrt{k/n})$ in mean absolute
value per insertion by Cauchy--Schwarz, since the mean integrated
squared residual there is at most $(k-1)\E\sum_c w_c s_c$.
For the other cells, conditional on anchor seeds, symmetrize the
independent contributions with an independent copy of the seeds and
independent random signs. For fixed seeds all squared Euclidean norms
of cell contribution vectors are bounded by
$\sum_c w_c\int_c(\mu(x)-p(x))^2\,dQ_X(x)$ by Cauchy--Schwarz.
The expected signed maximum is therefore $O(\sqrt{\log(2M)/n})$
after averaging over seeds and data.

For the row cost, add to the $k$ expected absolute suprema the term
 $k\sqrt{nA}\,\E_S\sum_c w_c s_c$.
It is convex in the kernel, and a bound $O(k\sqrt{A/n})$ on the cost
gives $\E_S\sum_c w_c s_c=O(1/n)$ uniformly. Separation, summation of
the additive hybrid and the same seed extraction give \eqref{eq:oireg}.
This completes the proof of Theorem~\ref{th:oi}.

\end{document}